\documentclass[11pt]{article}
\usepackage[a4paper,margin=23.5mm,bottom=22mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,microtype,tikz,booktabs,array}
\definecolor{ink}{RGB}{20,51,81}
\definecolor{sea}{RGB}{0,105,106}
\definecolor{fire}{RGB}{166,61,20}
\usepackage[colorlinks,allcolors=sea,bookmarksnumbered=true,pdfauthor={Eren Ercan},pdftitle={Initial volume, oscillations of time averages and Lyapunov growth under perturbations}]{hyperref}
\newtheorem{theorem}{Theorem}\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}\newtheorem*{question}{Question}

\newcommand{\diam}{\operatorname{diam}}\newcommand{\dist}{\operatorname{dist}}

\newcommand{\pr}[1]{\phantomsection\label{pr:#1}}
\newcommand{\lnk}[1]{\hyperref[#1]{\ref*{#1}}\quad\hyperref[pr:#1]{proof}}
\title{\vspace{-11mm}Initial volume, oscillations of time averages\\and Lyapunov growth under perturbations}
\author{Eren Ercan\\[-1pt]\small\texttt{eren321@gmail.com}}\date{}
\begin{document}\maketitle\vspace{-6mm}
\begin{abstract}\noindent
For a generic diffeomorphism in the full $C^r$ topology, the initial volume gaining a new switch of return frequency tends to zero under arbitrary perturbations. This holds jointly over all counts at every fixed rational gap and almost every real gap. With any positive inward margin the comparison holds simultaneously for all gaps. We characterize joint limits at point-dependent times and match entire perturbed observation records to subsequences of the original record. At every base map we express the gain by a signed integral of inverse Jacobians in which all histories arriving at one position use the same future. A comparison with stationary sequences separates divergent volume at the base from the additional volume that can oscillate arbitrarily often nearby. The logarithmic cost of matching all running averages is comparable to the number of oscillations at two tolerances, independently of elapsed time.

For a fixed map, Hilbert's projective distance between alternating empirical limits bounds the exponential rate of compression of initial volume per alternation. The rate survives conditioning on arbitrarily weak observations of the future. For one randomly perturbed map used throughout each orbit, we bound cancellation of derivative growth over arbitrary partitions, with exponential tails at every rate below one at a prescribed switch count, independently of elapsed time. On smooth surfaces we obtain uniform bounds on smaller open sets for the volume of switching orbits with sufficient expansion. The volume already switching infinitely often at a generic map remains the central question in Takens' problem.
\end{abstract}
{\small\tableofcontents}

\clearpage
\begin{center}\small
\setlength{\tabcolsep}{3pt}\renewcommand{\arraystretch}{1.12}
\begin{tabular}{@{}>{\raggedright}p{42mm}>{\raggedright}p{93mm}>{\raggedright\arraybackslash}p{20mm}@{}}
\toprule
\textbf{Hypotheses}&\textbf{Conclusion}&\textbf{Result}\\\midrule
One initial ball&Signed formula for all new switches. Their union has vanishing volume at a generic base.&\lnk{flux}\\
Full $C^r$ topology&The local deficit splits into divergent volume and an excess which vanishes generically.&\lnk{category}\\
Prescribed approaching maps&Conditional laws at late times. Ordered matching of the whole record.&\parbox[t]{20mm}{\lnk{lawsT}\\[2pt]\lnk{matchrecord}}\\
Alternating empirical limits&Hilbert's distance controls fractional moments on every later prefix, also after noisy observations.&\lnk{hilbert}\\
Returns with a fixed gap&Sharp exponential rate for assignments of volume to arbitrary subsets of a prefix.&\lnk{alloc}\\
Stationary comparisons&Cost of matching every mean, even with pieces of the given orbit and a minimum length.&\parbox[t]{20mm}{\lnk{period}\\[2pt]\lnk{reuseT}}\\
Finite record distributions&Least unmatched mass by a maximum over cycles. Transfer at any switch count.&\parbox[t]{20mm}{\lnk{lp}\\[2pt]\lnk{relative}}\\
Random perturbations&All cuts and exterior powers, with a cost set by isolation at each visit.&\lnk{bound}\\
Positions at a stopping time&Exponential tail independent of elapsed time. A total bound on landing losses.&\lnk{stop}\\
Smooth surfaces&Growth on common ranges and uniform volume exclusion on smaller open sets.&\parbox[t]{20mm}{\lnk{surface}\\[2pt]\lnk{clock}}\\
Adaptive visits to a patch&Bounds for landing in targets chosen before each visit.&\lnk{landing}\\
\bottomrule
\end{tabular}
\end{center}
\section{New initial volume after a perturbation}
Let $m$ be smooth probability volume on a closed connected manifold $M$, $B$ a coordinate ball with smooth boundary and closure in the chart, and $m_B=m|_B/m(B)$. We work in the full space $\mathrm{Diff}^r(M)$, $1\le r\le\infty$ an integer or infinity, and use generic to mean residual. We ask whether the volume of initial points with divergent empirical measures can have a fixed positive lower bound for generic maps in a nonempty open set \cite{Takens}. A point has historic behaviour when its empirical probabilities diverge. We count volume at time zero, even when the orbits reach their first oscillations at unrelated times. We use a single ball throughout. Section~\ref{end} explains this choice and the half-volume threshold.

Put $w_i=1_B(f^ix)$ for $i\ge1$, and $A_n(w)=n^{-1}\sum_{i=1}^nw_i$. At the $j$th positive return $T_j$ the frequency is $j/T_j$. Record L if it is below $a$ and H if it is above $b$, with $0<a<b<1$. Ignore other times. Starting at L, let $S_N$ be the number of changes by time $N$, $S=\sup_N S_N$. A finite last return freezes this count. For example, for $0<z<1$, acting on $(1,0)^\top$ at successive retained letters by
\[
 M_{\rm L}=\begin{pmatrix}1&z\\0&0\end{pmatrix},\qquad
 M_{\rm H}=\begin{pmatrix}0&0\\z&1\end{pmatrix}
\]
leaves total mass $z^{S_N}$. Equivalently retain the two coordinates and accumulate the missing mass at each change. A test of a single count uses an absorbing state when the desired degree is reached. This separates time from the number of changes.

Write $E_s(f)=\{x\in B:S(f,x)\ge s\}$. To count new starts at level $s$ take $A=B\setminus E_s(f)$ and target $k(x)=s$. To count the union of the new starts over \emph{all} levels take $A=\{S(f,x)<\infty\}$ in $B$ and $k(x)=1+S(f,x)$. In either case the base orbit from $A$ never reaches its target.

\begin{figure}[!ht]\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,>=latex]
\fill[ink!4,rounded corners] (0,0) rectangle (15.8,6.85);
\node[anchor=west,ink] at (.35,6.4){\bfseries The same continuation must be used at every cut};
\draw[ink!30](.38,6.02)--(15.4,6.02);
\foreach \x/\i in {1/5,2.15/4,3.30/3,4.45/2,5.60/1}{
 \node[ink] at (\x,5.48){$f^{-\i}y$};
 \fill[sea] (\x,4.98) circle (.075);}
\draw[sea,thick,->](1,4.98)--(6.78,4.98);
\node[ink] at (7,5.48){$y$};\fill[ink] (7,4.98)circle(.1);
\draw[fire,thick,->](7.18,4.98)--(14.95,4.98);
\foreach \x/\w in {7.62/1,8.77/0,9.92/0,11.07/1,12.22/1,13.37/0,14.52/1}{
 \node[fire] at (\x,5.48){$\w$};\fill[fire] (\x,4.98)circle(.075);}
\foreach \y/\a/\s in {3.96/1/5,3.18/3.30/3,2.40/5.60/1}{
 \draw[sea,line width=2pt] (\a,\y)--(6.95,\y);
 \draw[fire,line width=2pt] (7.08,\y)--(12.8,\y);
 \node[ink,anchor=west] at (13,\y){$v_{\s}(\omega)$};
 \fill[sea] (\a,\y)circle(.093);}
\draw[dashed,ink!60](7,4.66)--(7,2.05);
\node[sea]at(3.5,1.65){old inverse densities};
\node[fire]at(10.92,1.65){one future word $\omega$};
\draw[ink!25](.4,1.2)--(15.4,1.2);
\node[ink] at(7.9,.64){$\displaystyle \sup_{\omega}\sum_n d_n v_n(\omega)\ \le\ \sum_n\sup_{\omega}d_n v_n(\omega)$};
\end{tikzpicture}
\caption{The incoming strings are suffixes of one backward itinerary at each of the two comparison points. A change of variables puts their future at the same $y$. The coefficients include both signs. Optimizing the future separately for each row can lose even complete cancellation.}\label{common}
\end{figure}

Consider a measurable $A\subset B$ and a positive integer target $k(x)$ on $A$, with $S(f,x)<k(x)$ there. Write $\tau_g$ for its first hitting time under $g$, possibly infinite. At the cut after $n\ge1$ steps let $y$ denote the position \emph{after} step $n$. Keep the visits at times $1,\ldots,n-1$ and the target as a label $\gamma$. One needs only the previous number of hits, last retained letter, and outstanding count in addition to the time. Define
\[
 u_{n,\gamma}(y)=\frac{|\det D_y f^{-n}|}{m(B)}
   1_A(f^{-n}y)1_{\{\text{old prefix at } f^{-n}y\text{ has label }\gamma\}}.
\]
Jacobians are relative to $m$. For $H=g f^{-1}$ put
\[
       d_{n,\gamma}(y)=|\det D_y H^{-1}|u_{n,\gamma}(H^{-1}y)-u_{n,\gamma}(y).
\]
For a binary continuation $\omega$ starting at time $n$ let $v_{n,\gamma}(z,\omega)$ be $z^j$ if the target is first reached at time $n+j$, zero if never. Thus $j=0$ is allowed. Put $\omega_g(y)=(1_B(g^i y))_{i\ge0}$.

\begin{theorem}\label{flux}
For every $0<z<1$,
\begin{equation}\label{balance}
 \int_A z^{\tau_g}\,dm_B
 =\int_M\sum_{n\ge1,\gamma} z^n d_{n,\gamma}(y)
                    v_{n,\gamma}(z,\omega_g(y))\,dm(y),
 \qquad z^\infty=0 .
\end{equation}
As $z\uparrow1$ this gives the new volume. For any neighbourhood $U$ of $f$, one upper bound on that volume simultaneously for every $g\in U$ is
\begin{equation}\label{upper}
 \liminf_{z\uparrow1}\sup_{g\in U}\int_M
 \max_{\omega\in C_U(y)}\sum_{n,\gamma}z^nd_{n,\gamma}(y)v_{n,\gamma}(z,\omega)\,dm(y).
\end{equation}
Here $C_U(y)$ may impose any common finite prefix restrictions valid for all maps in $U$, with Borel dependence on $y$. One can also take all binary words. For fixed $z$, truncating both $n$ and the continuation length at $D$ costs at most $4m_B(A)z^D/(1-z)$.

There is one residual set of $f$ such that for each fixed rational gap,
\begin{equation}\label{gain}
 \lim_{g\to f}m_B\left(\bigcup_{s\ge1}(E_s(g)\setminus E_s(f))\right)=0 .
\end{equation}
In particular the error is independent of the choice of a count even if the count is made after seeing the initial point and both maps.
\end{theorem}
\begin{proof}\pr{flux}
Compare an orbit using $f$ for $n-1$ steps then $g$ forever with one using $f$ for $n$ steps then $g$ forever. A change at step $n$ replaces $y$ by $Hy$ without changing the label. The difference of the two discounted outcomes, integrated after this change of variables, is the $n$th term in \eqref{balance}. Summation telescopes. Using $f$ through $D$ costs at most $z^D m_B(A)$ since the target is still unmet. At each cut the total integrated absolute density is at most $2m_B(A)$. This proves absolute integrability and both truncation estimates. For almost every $y$ the series is uniformly convergent in $\omega$, and each discounted term is continuous on the compact word space by finite truncation. Only targets at most $2D$ can contribute to the doubly truncated expression. Finite prefix maxima are measurable by enumeration, and the integrated absolute tail estimate gives the claimed maximum in the limit. In particular the two densities at a cut use the \emph{same} $\omega_g(y)$, although one label is transported from $H^{-1}y$. This justifies taking a single maximum after summation. Monotone convergence applies on the left of \eqref{balance}. In particular one need never interchange an undiscounted signed sum and an infinite-time limit.

For fixed $s$, $m_B(E_s)$ is lower semicontinuous, being the supremum of finite-time continuous functions. Continuity for finite times follows from the nullity of the finitely many inverse images of the boundary. At a simultaneous continuity point the mass lost from each $E_s(f)$ tends to zero by finite witnessing, and hence so does the mass gained. For the union in \eqref{gain} retain the first $K$ counts and bound the remaining new starts by $m_B\{K\le S(f)<\infty\}$. Indeed, if a new count above $K$ is reached and the old count was below $K$, the start is already new at $K$. An infinite old count admits no gain. Thus, writing $G(g,f)$ for the union in \eqref{gain},
\[
 m_B(G(g,f))\le\sum_{s=1}^K m_B(E_s(g)\setminus E_s(f))
                  +m_B\{K\le S(f)<\infty\}.
\]
Take the neighbourhood limit first and then send $K$ to infinity. The residual set comes from the countably many finite-count masses. This argument gives no uniformity as the gap shrinks.
\end{proof}

The distinction between \eqref{balance} and \eqref{gain} matters for a map chosen by a probability law. The first holds at that map without a continuity assumption. A bound on \eqref{upper} is sufficient there. The generic assertion concerns all nearby maps but says nothing about the size of $E_\infty(f)=\bigcap_s E_s(f)$.

\begin{corollary}\label{gaps}
Write $S_g(a,b)$ for the count, including the initial virtual low. On the same residual set \eqref{gain} holds also for Lebesgue almost every real pair $0<a<b<1$. For every $\delta>0$, outside a single set of starts of $m_B$-mass tending to zero as $g\to f$,
\[
 S_g(a,b)\le S_f(a+\delta,b-\delta)
 \quad\text{for all }0<a<b<1,\quad b-a>2\delta .
\]
\end{corollary}
\begin{proof}\pr{gaps}
Increasing the lower threshold and decreasing the upper one preserves each ordered alternating witness. Use a finite rational grid of mesh below $\delta$ and round both thresholds inward. The union of the exceptional sets for the rounded pairs has vanishing volume by \eqref{gain}. For the first assertion use the coordinates $(a+b,b-a)$. For each start and fixed sum the count is monotone in the width. After replacing a count $s$ by $s/(1+s)$, with infinity mapped to one, this gives a bounded function with at most countably many discontinuities. The counts are jointly Borel by finite witnessing. Fubini gives continuity from smaller widths for almost every start at almost every fixed pair. At a finite count continuity forces equality for all sufficiently small changes, and an infinite count cannot increase. Let $\delta$ decrease in the simultaneous comparison and use bounded convergence on the exceptional starts for the base map.
\end{proof}

\subsection*{First visits and repeated interventions}
Only steps with $f$-input in the closed support of the change from $f$ to $g$ contribute, in the sense that $u$ can be restricted to its image by $f$ before forming $d$. Outside this image $H$ is the identity. Sum separately over first visits to the support and over later ones. Here the label may retain the extra first-visit flag. The first sum has a limit even without a discount since the first visits from different times have disjoint initial sets, hence total variation at most $2m_B(A)$. At a site $Q$ the incoming measure is the sum of the pushforwards of $m_B|_A$ restricted to the different first-visit times. Choosing a single action there uses the \emph{sum} of those densities. The later terms of \eqref{balance} include repeated visits in every order.

There is a useful complementary upper bound if one action captures an entire set at a site. Suppose finitely many disjoint sites $Q_i$ with finite action menus can be activated in any combination with one action per active site, the orbit unchanged until its first active visit. Suppose an action $a$ at $i$ sends $D_{ia}\subset Q_i$ into a sink basin regardless of other choices. For starts outside the original sink basins, list the distinct sites in order of first appearance, writing $y_i$ for the position at that visit. Activate independently with probabilities $p_i$. Then the mass captured by some one allowed map is at least
\[
 \sum_i p_i\max_a\int_{\{i\ {\rm listed}\}}1_{D_{ia}}(y_i)
                        \prod_{j\ {\rm earlier}}(1-p_j)\,dm_B .
\]
Indeed choose an action maximizing each pooled integral and sum the disjoint first-activation events. For shrinking neighbourhoods the new basin mass tends to zero at continuity points of total sink basin volume, since compact subsets of the old basins persist. This argument requires a simultaneous action on all the listed sites. For fixed actions the displayed expression is affine separately in each $p_i$, so its optimum over probabilities and actions is attained by a deterministic subset and one common action per site. With arbitrary menus replace maxima by suprema. For example, suppose among the first $L$ distinct sites a fraction $\theta$ of the positions admit capture by the chosen actions on a set of starts of mass $h$. With $p_i=1/L$ the captured mass is at least $h\theta/\mathrm e$, by $(1-1/L)^{L-1}\ge 1/\mathrm e$ for $L>1$ and directly for $L=1$. Formula \eqref{balance} needs only the one comparison map.

\section{The cost of reproducing running averages}
A different comparison works without a Jacobian or a bound on the time to a switch. We call a word law stationary if it comes from a shift-invariant process. Sampling a periodic list at a uniform phase is one example. To see why the phase matters, a constant mean costs nothing to reproduce. For a single change after a long wait, a positive fraction of phases can still give almost the same averages. Several changes require a nested choice of origins.

For $w=(w_1,\dots,w_N)\in[0,1]^N$ let $J_\eta(w)$ be the largest $k$ for which there are $k$ ordered pairs of indices
\[
 1\le p_1<q_1\le p_2<q_2\le\cdots\le p_k<q_k\le N,\qquad
 |A_{p_i}(w)-A_{q_i}(w)|>\eta .
\]
Set $d_N(w,v)=\max_{n\le N}|A_n(w)-A_n(v)|$. For $0<e<1/16$ take the grid $\mathcal A_e=\{j/m:0\le j\le m\}$, $m=\lceil 8/e\rceil$. Write $P_e(w)$ for the greatest probability of $d_N(w,V)\le e$ under a stationary law on this alphabet.

\begin{theorem}\label{period}
There are positive constants depending only on $e$ such that
\begin{equation}\label{cost}
 c_e J_{4e}(w)-C_e\ \le\ -\log P_e(w)\
                       \le C_e(1+J_{e/1000}(w)).
\end{equation}
A period of length $N$ suffices for the right inequality. For the left inequality one can allow arbitrary stationary $[0,1]$ observations. More generally, the stationary probability of the entire set $\{J_{2e}(V)\ge k\}$ is at most $C_e\exp(-c_e k)$.
\end{theorem}
\begin{proof}\pr{period}
A grid of mesh at most $e/4$ furnishes finitely many intervals of width at least $e$ in $(0,1)$, one strictly traversed by each change of size $>2e$. Thus some interval is traversed in one direction at least a fixed multiple of $k$ times. The traversals give ordered crossings, by using the disjoint pairs that traverse it that way. For an upward traversal use $1-V$ and for a downward one use $V$. Ivanov's downcrossing inequality \cite[Theorem~1.1]{I} for a nonnegative observation over a probability-preserving map gives at most $(a/b)^l$ for $l$ downcrossings from above $b$ to below $a$. Summing over the fixed list proves the exponential estimate. A match to $w$ preserves the indicated pairs with loss at most $2e$.

For the converse put $\beta=e/8$, $\eta=e/1000$, $\theta=e/1000$, and take $K=\lceil100/e\rceil$. Starting with $p=1$, take $n$ to be the first later time with $|A_n(w)-A_p(w)|>\eta$, or $N$ if there is none. Continue from $n$ until reaching $N$. There are at most $1+J_\eta(w)$ stages. Reserve space for a later correction by putting
\[
                           u_i=\beta+(1-2\beta)w_i .
\]
Thus $|A_d(u)-A_p(u)|\le\eta$ for $p\le d<n$.

Maintain a real word of length $p$ with the \emph{same total} as $u_1,\ldots,u_p$. Its good origins $z$ are integers $0\le z\le\theta p$, with
\[
 \left|l^{-1}\sum_{i=1}^l v_{z+i}-A_l(u)\right|\le e/2
                             \qquad(1\le l\le p-z).
\]
Begin with $u_1$ and origin zero. Extending the word by the unchanged letters $u_{p+1},\ldots,u_n$ keeps these origins good. Indeed for $l>p-z$ with $l+z\le n$ the discrepancy in sums is at most $2z$ by equality of totals. When $n<16Kp/\theta$ this extension loses at most a factor $16K/\theta$ in the fraction of good origins.

\begin{figure}[!ht]\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,>=latex]
\fill[ink!4,rounded corners] (0,0) rectangle (15.8,6.1);
\node[ink,anchor=west]at(.32,5.71){\bfseries Preserving a positive fraction of starting phases across a long wait};
\draw[ink!30](.4,5.32)--(15.4,5.32);
\draw[sea,fill=sea!12](1,4.07)rectangle(5.8,4.79);
\fill[sea] (1,4.07)rectangle(1.95,4.79);
\foreach \x in {1.09,1.26,1.51}{\fill[white](\x,4.41)circle(.055);}
\node[sea]at(3.84,4.42){unchanged to $Kp$};
\node[ink,anchor=west]at(6.35,4.45){Extend the old word of length $p$ to a block.};
\draw[ink,->] (3.36,3.98)--(3.36,3.41);
\foreach \i in {0,...,5}{
 \pgfmathsetmacro{\xx}{1+.82*\i}
 \draw[sea,fill=sea!12](\xx,2.43)rectangle ++(.82,.75);
 \fill[sea](\xx,2.43)rectangle ++(.19,.75);
 \fill[white](\xx+.1,2.8)circle(.042);}
\draw[fire,fill=fire!11](5.92,2.43)rectangle(10.84,3.18);
\node[fire]at(8.38,2.81){correct the total};
\draw[ink,fill=white](10.84,2.43)rectangle(15.14,3.18);
\node[ink]at(12.99,2.81){copy the record};
\foreach \x/\p in {1/0,5.92/R,10.84/2R,15.14/n}{\node[ink]at(\x,2.05){$\p$};}
\draw[sea,thick,<->](1.09,1.61)--(2.62,1.61);
\node[sea,anchor=west] at(2.9,1.6){keep origins in early copies};
\draw[ink!25](.36,1.19)--(15.44,1.19);
\node[ink]at(7.9,.61){At $2R$ the sum agrees with the old record. Later averages incur no accumulated error.};
\end{tikzpicture}
\caption{Lengths are schematic. The white marks represent retained origins. Making the repetition occupy a fixed fraction of the new interval prevents a long wait from consuming an arbitrarily large fraction of them.}\label{repeat}
\end{figure}

Otherwise let $P=Kp$, $R=P\lfloor n/(3P)\rfloor$. Thus $n/4\le R\le n/3$. Repeat the length-$P$ extension through $R$. On $(R,2R]$ use $u_i+A_R(u)-A_P(u)$ and subsequently $u_i$. The correction has modulus at most $2\eta<\beta$, and the total agrees at $2R$ and thereafter. Keep the good origins in the first $\lfloor\theta R/P\rfloor$ copies. Their offsets $z'$ are at most $\theta R$ and their fraction among $n$ positions is at least $\theta/(8K)$ times the previous fraction.

For a retained origin write $z'=jP+z$. Through length $P-z$ use the extension estimate. For $P-z<l\le R-z'$ compare with the unshifted repeated block at offset zero, at cost at most $2z/l$. Complete blocks have mean $A_P(u)$. The last partial block has sum within $2\eta$ times its length of that mean times length when its length is at least $p$, by equality at $p$. A shorter end costs at most $p$. Comparing with $A_l(u)$ gives total error at most $2z/l+4\eta+p/l<e/2$. For $l>R-z'$ with $l+z'\le n$, the sum through $l+z'$ differs from the original by at most $2\eta R$, because the correction decreases the discrepancy to zero. Thus the error is at most $(2\eta R+2z')/l<e/2$. This closes the induction. At the last stage wrap the word cyclically. Lengths extending beyond its end cost at most $2z'/(N-z')$ by equality of totals, with $z'$ the final offset. Rounding once to the grid costs at most $e/8$, and replacing $u$ by $w$ at most $\beta$. Multiplying the retained fractions proves \eqref{cost}.
\end{proof}

\section{Using pieces of the same orbit}\label{reuse}
We can dispense with both the grid and the new letters used to correct totals. This gives a comparison for the full empirical measure, with restrictions on the sequence of states used by the stationary process.

Give a compact metric space $X$ diameter at most one. For a list $x_1,\ldots,x_N$ let $\mu_l=l^{-1}\sum_{i\le l}\delta_{x_i}$. Fix any $1\le L\le N$. Use $W_1$ between averages and restrict the indices defining $J_\eta$ and the matching distance to $[L,N]$. We use $J_\eta^{L,N}$ for this count. Among cyclic lists of length $N$ made by concatenating consecutive segments of the given list, each of length at least $L$, let $p$ be the largest fraction of phases for which the two empirical measures have distance at most $e$ for \emph{every} $L\le l\le N$. Segments may be repeated.
\begin{theorem}\label{reuseT}
For every $0<e<1/16$ one has
\[
 c_{e,X}J_{6e}^{L,N}-C_{e,X}\le -\log p\le C_e(1+J_{e/1000}^{L,N}).
\]
The constants are independent even of $L$. The upper bound uses a single cyclic list per record. When the input is an orbit, every step of the comparison record is a step of the original map apart from the junctions, which are at least $L$ steps apart. The upper bound works in any normed space for a list of vectors of diameter at most one.
\end{theorem}
\begin{proof}\pr{reuseT}
For the lower estimate use Kantorovich duality and a finite $e/2$-net in the uniform norm of the one-Lipschitz functions normalized to vanish at one point. Translate each test to $[0,1]$. A change of $6e$ gives a change greater than $4e$ in the comparison law, hence greater than $2e$ for one test. If the net has $d$ elements, at least $J_{6e}^{L,N}/d$ ordered pairs with disjoint interiors work for the same test, which may depend on the phase. Use the stationary bound in Theorem~\ref{period} and a finite union. This estimates the whole set of such comparison records under any stationary law.

For the upper estimate work with the vectors $\delta_{x_i}$ translated by a fixed probability, in the dual Lipschitz norm on differences. Put $\eta=\theta=e/1000$ and $K=\lceil100/e\rceil$. Start the induction of Figure~\ref{repeat} at $p_0=L$, keeping every origin $0\le z\le\theta L$. Here and below use $p_0$ for the current length. Require the error in the total to be at most $\eta p_0$, and the mean error at each retained origin at most $e/2$ for lengths $L\le l\le p_0-z$. The initial word meets both conditions. Use the same first-change rule with threshold $\eta$. Extending by the original list to length $n$ keeps both estimates since for $l>p_0-z$ the error in the sum is at most $\eta p_0+2z$. At every stage the word ends with the original final interval of length at least $L$, so appending letters continues this interval.

For $n\ge16Kp_0/\theta$ repeat through $R$ as before, now with $P=Kp_0$, and copy the original $(R,n]$ with \emph{no correction}. The discrepancy at $R$ is bounded by $R(2\eta+\eta/K)$, because the extended block mean differs from $\mu_P$ by at most $\eta/K$. As $R\le n/3$ the required total error follows. All new pieces have length at least $L$. Keep the same early copies. For $P-z<l\le R-z'$ each complete block costs at most $(2\eta+\eta/K)P$ relative to $\mu_l$. The last partial block of length $d\ge p_0$ costs at most $2\eta d+\eta p_0$, and a shorter block at most $p_0$. Including the offset gives error at most $3\eta+(2p_0+2z)/l<e/2$. For $l>R-z'$ use the discrepancy at $R$ plus $2z'$, divided by $l$. The final wrap costs at most $(\eta n+2z')/(n-z')$. Thus each stage preserves at least a fixed fraction of the origins, starting from a fraction at least $\theta$. No dimension enters this construction.
\end{proof}

Here is a consequence with both limits in time and the perturbation quantifier explicit. Fix $f$ and a region $A$ of initial points. For an orbit of $g$ let $p_{L,N}^g(x,e)$ denote the optimal phase fraction just defined. For any prescribed choice of a finite $L=L(e)$,
\begin{equation}\label{true}
 \lim_{e\downarrow0}\inf_{D<\infty}\limsup_{g\to f}\sup_{N\ge L}
       m\{x\in A:-\log p_{L,N}^g(x,e)>D\}
   =m\{x\in A:\mu_n^f(x)\text{ diverges}\}
\end{equation}
at generic $f$ in the full space. The same residual set works for every measurable $A$. Indeed Theorem~\ref{reuseT} squeezes the left side between the corresponding oscillation tails, since omitting the first $L-1$ lengths costs at most $L$ pairs at each fixed $e$. For rational thresholds and fixed count, existence of the required pairs is open in the map and initial point by strict witnessing. At common continuity points of these volumes for the whole manifold both losses and gains tend to zero, as in \eqref{gain}, hence also on every region. Take the counts to infinity and then decrease the thresholds. The variable $p$ is measurable by the finite choice of cuts and segments. This proves \eqref{true}.

In particular a concentration estimate on just the tails of the optimal phase costs suffices, with jumps as far apart as desired at each tolerance. Sending $L$ to infinity at a fixed horizon or identifying the new cyclic sequence with a periodic orbit of $g$ would change the assertion.

\section{Matching initial volume to a stationary distribution}
Let $P$ be a probability on a finite set of records of length $N$ in $[0,1]$. Its weights may be the initial volumes of all histories giving each record. For $C\ge1$ define $D_{e,N}(P,C)$ to be the least unmatched mass in the following problem. Use a nonnegative array $\gamma(w,v)$ supported on $d_N(w,v)\le e$, $v\in\mathcal A_e^N$. Its first marginal must be at most $P$ and its second at most $C Q$ for some stationary $N$-word law $Q$. Maximize the mass and subtract from one. The density bound is imposed \emph{after summing} over all histories using the same word.

\begin{theorem}\label{lp}
For constants as in Theorem~\ref{period}, enlarged if needed,
\begin{align}
 P\{J_{4e}\ge k\}&\le D_{e,N}(P,C)+CC_e \exp(-c_e k),\label{L}\\
 D_{e,N}(P,\exp(C_e(1+k)))&\le P\{J_{e/1000}>k\} .\label{U}
\end{align}
One has the dual formula
\begin{equation}\label{dual}
 D_{e,N}(P,C)=\max_{0\le h\le1}
 \left\{P h-C\max_{\text{cycles }Z}\frac1{|Z|}\sum_{v\in Z}
                      \max_{w:\ d_N(w,v)\le e}h(w)\right\}.
\end{equation}
Here $h$ is a price on the input words, the empty maximum is zero and the cycles are in the directed graph with edges $v$ from its length-$(N-1)$ prefix to its length-$(N-1)$ suffix.
\end{theorem}
\begin{proof}\pr{lp}
Matched starts with the indicated oscillations use observations with $J_{2e}\ge k$, so domination and Theorem~\ref{period} prove \eqref{L}. For every word with at most $k$ smaller oscillations take its constructed stationary law conditioned on good phases. The density relative to its unconditioned law is at most $\exp(C_e(1+k))$. Mix these couplings using the original weights, filling the unused part of the reference probability arbitrarily. This proves \eqref{U}.

Stationary word laws are precisely the unit circulations. Indeed stationarity gives balance at each vertex, and following positive edges until a repeat and subtracting the minimum on that cycle gives a finite decomposition into periodic laws. For fixed $Q$, the least unmatched mass by finite max-flow min-cut is the maximum over sets $E$ of $P(E)-C Q(\{v:\exists w\in E,\ d_N(w,v)\le e\})$. Using $h=1_E$ gives the same maximum over prices in \eqref{dual} before optimizing $Q$, by integrating the level sets. To exchange the extrema take variables $0\le b_v\le1$ with $b_v\ge h(w)$ on allowed edges. The payoff $Ph-CQb$ is bilinear on compact polytopes. Finite minimax applies, and maximizing $Qb$ gives the maximum cycle mean. Minimize $b$ coordinatewise to finish.
\end{proof}

For a process on a fixed finite alphabet in $[0,1]$ write $D_e(P,C)=\sup_N D_{e,N}(P_N,C)$. The finite values increase by restriction. One stationary probability and one subcoupling work for \emph{all} lengths with unmatched mass $D_e$. Indeed extend the finite couplings by conditional laws of the given process and a stationary extension of the reference on their cylinders, then pass to a weak limit on the two compact sequence spaces. The mass inequalities pass by testing continuous functions, and the matching tests are closed. This includes the comparison of two maps below.

There is a useful way to apply the matching test to stable arcs. For example suppose that, after sampling a phase of a cycle, one transports a fraction of its mass to positions with future observations that differ in partial sums by at most $K$ uniformly. Then the discrepancy of averages is at most $K/n$. In particular a Lipschitz observable of constant $L$ on a pair of orbits at distances at most $C_0e^{-\sigma i}$ has $K\le LC_0/(1-e^{-\sigma})$. One may omit an initial segment of lengths in the cost and pay for that segment in \eqref{L} by subtracting its length from $k$. There is no separate capacity for different stable arcs mapping to the same comparison word. Only the total transported mass divided by the reference mass enters. This is why abundant long stable arcs alone do not imply a bound on $C$.

\section{Divergent volume and the excess on convergent starts}
Use the visit record $w^g$ and its distribution $P_g$ from $m_B$. For a fixed measurable $A\subset B$, put
\[
 D_e^A(g,C)=m_B(A)D_e(P_g(\,\cdot\,|A),C).
\]
Use zero for a null domain and take the conditional law by restricting the initial points to $A$. Write $D_e^A(g,f;C)$ for the same expression on the coupled record
\[
                    v_i=\tfrac12(1+w_i^g-w_i^f).
\]
Both orbits start at the same point. Denote by $H_f$ the set in $B$ where $A_n(w^f)$ diverges, and put $R_f=B\setminus H_f$. In the next limits $\limsup_{g\to f}$ means the infimum over neighbourhoods of the supremum, including $f$.

\begin{theorem}\label{category}
At every $f$ the following limits exist and satisfy
\begin{align}
 \mathcal H(f)&=\lim_{e\downarrow0}\inf_{C\ge1}\limsup_{g\to f}D_e^B(g,C)
       =m_B(H_f)+\lim_{e\downarrow0}\inf_{C\ge1}\limsup_{g\to f} D_e^{R_f}(g,f;C).
                                                        \label{decomp}
\end{align}
The identity remains true if the neighbourhood suprema at each step use any dense set, or essential suprema for a probability of full support there. For generic $f$ the second term vanishes. The equalities use open sets in the full topology, and all neighbouring maps in the first assertion.

In particular generic almost sure convergence of the empirical measures is equivalent to the following. For every nonempty open set, every sufficiently small rational $e>0$ and every $\eta>0$, there are a nonempty smaller open set and one finite $C$ such that
\begin{equation}\label{bounded}
       D_{e,N}(P_g,C)<\eta\quad\text{at every map there and every }N .
\end{equation}
It suffices to use a fixed sequence of tolerances decreasing to zero.
\end{theorem}
\begin{proof}\pr{category}
Convergence here refers to the ball frequency. A density bound must be chosen before the horizon and the map in the smaller open set. For any of these record families $Y^g$, put
\[
 U_A(Y)=\lim_{\xi\downarrow0}\inf_k\limsup_{g\to f}
                 m_B\{x\in A:J_\xi(Y^g)=\sup_N J_\xi(Y^g|_N)\ge k\}.
\]
Here $Y^g|_N$ denotes the first $N$ letters. By \eqref{L} and \eqref{U} this equals the corresponding limit of deficits. Indeed, at fixed $e$ squeeze the infimum over $C$ between the two expressions at $4e$ and $e/1000$. This proves existence even though the grids change. The same squeeze at a single map, with no neighbourhood limit, gives the measure of divergence, by the Cauchy criterion.

On $H_f$, for every fixed $k$, a finite horizon witnesses $k$ oscillations outside arbitrarily small error in the subset with limiting oscillation greater than $2\xi$. The witness persists in measure at every nearby map by finite cylinder continuity. Hence the term from $H_f$ in $U_B(w)$ is additive. For the lower estimate add this uniform mass to the supremum on $R_f$ before taking the infimum over $k$, then decrease $\xi$ to zero. The upper estimate is immediate. On $R_f$ one has
\[
 J_{\xi}(w^g)\le J_{\xi/2}(w^f)+J_{\xi/4}(v),\qquad
 J_{\xi}(v)\le J_\xi(w^g)+J_\xi(w^f).
\]
Assign each witnessing pair to a term giving the indicated change. The $f$ terms have tails tending to zero on $R_f$. Splitting the thresholds $k$ between the two terms proves $U_{R_f}(w)=U_{R_f}(v)$, hence \eqref{decomp}.

For each fixed horizon the cylinder masses vary continuously, even after restricting to any fixed measurable region. Formula \eqref{dual} gives continuity in those masses. The count and deficit tests at arbitrary horizons are suprema of these continuous functions. This proves the assertions about dense sets and essential suprema. At common continuity points of $g\mapsto m_B\{J_\xi(w^g)\ge k\}$ for rational $\xi$ and all integers $k$, $U_B(w)=m_B(H_f)$. This proves the generic assertion. If that measure is generically zero, take such a point in the given open set and use \eqref{decomp} and monotonicity of the count test in $\xi$ to obtain \eqref{bounded}. Conversely intersect the dense open unions obtained with tolerances and errors tending to zero. The single-map squeeze proves nullity of $H_f$ there. The final step from the ball to empirical measures is proved in Section~\ref{end}.
\end{proof}

A finite-time version gives bounds at a chosen count, including when the reference map falls outside the residual set. The following statement also distinguishes return indices from ordinary times.

\begin{theorem}\label{relative}
Take $0<a<b<1$, $\Delta=b-a$ and $0<e<\Delta/16$. For $s\ge4$, $l=\lfloor s/4\rfloor$, all $C\ge1$ and all $g$,
\begin{align}
 m_B(A\cap E_s(g))\le\
 &m_B\{x\in A:J_{\Delta/2}(w^f)\ge l\} \nonumber\\
 &+ D_e^A(g,f;C)+m_B(A)CC_e\exp(-c_e l).                   \label{relativeeq}
\end{align}
One can replace the first two terms by $D_e^A(g,C)$ alone and then use $\lfloor s/2\rfloor$ in the exponential. Taking $A=B\setminus E_s(f)$ controls the new volume at that level. The error is independent of all return times.
\end{theorem}
\begin{proof}\pr{relative}
The $s$ changes give $\lfloor s/2\rfloor$ disjoint pairs of real letters at return times with opposite signs. Each gives a change greater than $\Delta$ in the ordinary averages of $w^g$. At least $l$ pairs give a change greater than $\Delta/2$ for $w^f$ or at least $l$ give a change greater than $\Delta/4$ for $v$. Apply \eqref{L} and increase the horizon. The direct version uses only $w^g$. The first term in \eqref{relativeeq} must allow the base oscillations to occur at other levels since adding a constant to late frequencies can move a gap.
\end{proof}

\subsection*{What the formula charges at a discontinuity}
For example, suppose a positive mass $c$ reaches every count across a fixed gap on a residual subset of an open set $\mathcal O$. Fix \emph{any} $f$ there and assume $m_B(H_f)<c$. For every $e<\Delta/16$, arbitrarily large $l$ and $C_l=\exp(c_e l/2)$, \eqref{relativeeq} gives
\[
 D_e^{R_f}(g,f;C_l)\ \ge\ c-m_B(H_f)-o(1)
\]
on that residual subset, uniformly in $g$ as $l\to\infty$. This also gives a finite witness of any strictly smaller bound inside every smaller open set. No distribution on maps has been chosen. For any full-support law the essential supremum has the same lower bound. For each prescribed $l$ one may in addition take the horizon sufficiently large that the finite deficit exceeds a smaller bound on a set of positive law. Its probability can depend on $l$.

There is a corresponding distinction for bounds at stopping times. Suppose a probability $\Pi$ in an open set gives a bound
\[
 {\mathbb E}_\Pi m_B\{\tau_s<\infty,\ \mathcal L_s>t\}\le C_0\exp(-t/2)
\]
for a loss $\mathcal L_s$ continuous at each finite decision off the null boundary tests. For example a loss at a fixed count can be the maximum over partitions of the sum of log norms on the pieces minus the full log norm and prescribed costs of isolating the cuts. Infinite isolation costs at repeated positions discard those cuts. Only the displayed probability estimate is assumed here. Choose $f$ with volume at most $2C_0\exp(-t/2)$ at a specified $s,t$. On $E_s(f)$ truncate to a finite stopping time bound outside mass $\eta$. Continuity there off the boundaries and bounded reverse Fatou give, for every sufficiently close $g$,
\begin{align*}
 m_B\{\tau_s(g)<\infty,\ \mathcal L_s(g)>t+1\}
 &\le 2C_0 e^{-t/2}+2\eta+
                   m_B(E_s(g)\setminus E_s(f)).
\end{align*}
The last term now has \eqref{balance}, \eqref{upper} and \eqref{relativeeq} with a fixed old initial region. In particular if the right side of \eqref{relativeeq} is small uniformly there, the transfer is valid even at a discontinuity of other count volumes. Conditioning the law instead on a positive-probability set of mass $p$ costs $2\log(1/p)$ in the loss threshold by division. Essential suprema in Theorem~\ref{category} cannot be replaced by expectations.

\section{Joint limits along prescribed perturbations}\label{laws}
The finite-count argument in Theorem~\ref{flux} has a counterpart for all late empirical observations. Let $y_n(f,x)$ be any fixed sequence of continuous observations with values in a compact metric space $(Y,d)$. It can include simultaneously the empirical measure, the terminal position and the normalized logarithms of all singular values, compactifying real coordinates by $\arctan$. Write
\[
 K_N(f,x)=\overline{\{y_n(f,x):n\ge N\}},\qquad
 V_f(x)=\bigcap_N K_N(f,x).
\]
We assume $M$ has positive dimension.

\begin{theorem}\label{lawsT}
At a generic $f$, for all measurable $A\subset M$ and every finite integer function $F$,
\[
 \lim_{N\to\infty}\limsup_{g,h\to f}\int_A
 \sup_{\substack{n,m\ge N\\m\ge F(n)}}d(y_n(g,x),y_m(h,x))\,dm_M(x)
 =\int_A\diam V_f(x)\,dm_M(x),
\]
where $m_M=m$ and $g,h$ may range independently over any dense families. Without the time gap both limits exist in $L^1$ before integration.

More precisely, prescribe any finite or countably infinite array $g_{j,i}\to f$ as $j\to\infty$ in each column. For $x$ sampled from volume, the possible weak limits of
\[
 \left(x,\big(y_{n_{j,i}(x)}(g_{j,i},x)\big)_i\right)
\]
are exactly the laws with first marginal $m$ whose conditional laws at almost every $x$ are supported on the corresponding power of $V_f(x)$. Each time is measurable, has finite range and tends uniformly to infinity. Each successive time can exceed any prescribed finite integer function of the preceding times.
\end{theorem}
\begin{proof}\pr{lawsT}
For a countable dense list of $z\in Y$ take common continuity points of the upper semicontinuous integrals of $d(z,K_N(f,x))$ for every $N$. Upper semicontinuity holds pointwise, since these distances are infima of continuous functions. The positive part of an increase tends to zero in mean. Continuity of the integral gives the same for decreases. A finite net in $Y$ now gives convergence of $K_N(g,\cdot)$ to $K_N(f,\cdot)$ in mean Hausdorff distance. Nested compactness gives the same convergence from $K_N(f,\cdot)$ to $V_f$ as $N$ increases. In particular
\[
 \lim_{N\to\infty}\limsup_{g\to f}
 \int_M\sup_{n\ge N}d(y_n(g,x),V_f(x))\,dm(x)=0.
\]
The two Hausdorff distances for $g,h$ bound the change in the unrestricted supremum at fixed $N$. With a gap, finite admissible pairs at $f$ give the lower bound by continuity and exhaustion, since either end of a diameter can be approximated arbitrarily late after the other. This proves the integral statements.

The displayed distance estimate gives necessity for the conditional laws. Indeed $V_f$ is a Borel compact-set-valued map by the distance tests. Restrict to a compact set of arbitrarily large volume on which it is continuous by Lusin's theorem. Extend the bounded continuous distance there to the full product and use the fixed first marginal to pass to weak limits.

For sufficiency first use finitely many columns. Assign to each target tuple over $x$ the first admissible tuple of times in an enumeration approximating it within $\epsilon$ at $f$, with any fixed lower bound. Such times exist by successive approximation, and the choice is Borel. Retain finitely many choices carrying all but $\epsilon$ of the law and assign one admissible tuple to the rest. Partition $M$ finely enough that $x$ and all retained observations vary by less than $\epsilon$ on each piece. Split its nonatomic volume in the proportions of the choices over the piece. Times now depend only on $x$, and integration of bounded Lipschitz tests changes by $O(\epsilon)$ for a fixed number of columns. By finite-time continuity these choices work on all sufficiently late rows of the given array. Diagonalize with increasing lower bounds and decreasing errors. For countably many columns increase the retained prefix and fill the remaining columns by admissible constants, possible since earlier times have finite ranges.
\end{proof}

\begin{corollary}\label{matchrecord}
At the same generic $f$ as in Theorem~\ref{lawsT}, fix $\epsilon,\eta>0$, any required initial length and any finite integer lower bounds on a new time in terms of its index and all previous times. There exist a longer length $N$, finite deterministic upper bounds $b_n$ and a neighbourhood of $f$ with the following property. For each $g$ there, outside a set of volume below $\eta$ depending on $g$, there are strictly increasing measurable times $k_n(x)\le b_n$ with
\[
 k_n=n\quad(n\le N),\qquad
 \sup_{n\ge1}d(y_n(g,x),y_{k_n}(f,x))<\epsilon .
\]
The prescribed lower bounds hold for $n>N$. The choice at step $n$ uses only the current observation of $g$, the base record and the previous choices.
\end{corollary}
\begin{proof}\pr{matchrecord}
By the mean distance estimate in the preceding proof, choose $N$ and the neighbourhood so that except on mass below $\eta/2$ every later observation is within $\epsilon/4$ of $V_f(x)$. Shrink the neighbourhood for the first $N$ observations by compactness and continuity. At each later index take a deterministic starting time larger than the preceding bound and all prescribed lower bounds for the finitely many possible earlier tuples. The observations of $f$ from there through $b_n$ form an $\epsilon/4$-net of $V_f(x)$ eventually as $b_n$ increases, by the definition of a cluster set and compactness. Choose $b_n$ to allow failure on mass below $\eta 2^{-n-1}$. These tests are measurable by compact-set measurability. Use the closest observation in each such finite block, breaking ties by the earliest time. The sum of all exceptional masses is below $\eta$.
\end{proof}

In the empirical case use the metrics $\min(1,a d)$ for integers $a\uparrow\infty$. The right hand sides increase to the historic volume in $A$. For a smooth surface apply the joint version also to the top rate. Almost every historic start has nonpositive upper exponent by Burguet's theorem \cite{B}. Thus for any $\eta,\tau>0$, near a generic map there is a common $N$ such that at each nearby map, outside mass $\eta$ of the \emph{original} historic set, every top rate from $N$ onwards is at most $\tau$. These points can also be kept outside the new sink basins, after spending part of the same error on the increase of those basins as in Section~1. This conclusion keeps the initial region fixed. It leaves open whether the time averages there continue to diverge.
\section{The volume cost of alternating empirical limits}\label{mass}
The previous comparison allowed a stationary law chosen for the records. We now work on the original manifold. Several starts may use the same future return. The following estimate charges each destination at most once, even if the windows are chosen after the entire orbit is known.

For a measurable set $B$ of positive volume let $R^i x=f^{T_i}x$ at the successive returns, with $T_0=0$. Write $J_i(x)=|\det D_x f^{T_i}|$ and use $m_B$. Count $k$ \emph{real} low-to-high pairs in strictly increasing order through return $L$ for a gap $(a,b)$. For $0<\theta\le1$ take any set $W\subset[0,L)\cap\mathbb Z$ of at least $\theta L$ indices. Put
\[
 \rho=\frac{a(1-b)}{b(1-a)},\qquad
 Q=\frac{\theta}{2-\theta}\rho^{-k},\qquad
 S_Q(z)=\min_{\substack{0\le p_i\le1\\ \sum_{i\in W}p_i=Q}}\ \sum_{i\in W}p_i z_i .
\]
Thus $S_Q$ uses the smallest entries, with the last one taken fractionally if necessary.

\begin{theorem}\label{alloc}
Every such $W$ has size at least $Q$. For every nonnegative $w\in L^1(m_B)$,
\begin{equation}\label{amount}
 \int_B\sup_{L,W}S_Q\big((J_i(x)w(R^i x))_{i\in W}\big)\,dm_B(x)\le\|w\|_1 .
\end{equation}
For each measurable choice on a domain $A$ there are weights supported on its windows with row sums $Q1_A(x)$ and $\sum_i p_i(R^{-i}y)\le1$ almost everywhere, omitting missing terms. The exponential rate at $\theta=1$ is optimal even for smooth periodic maps of spheres of dimension at least two. For $0<p<1$,
\begin{equation}\label{fraction}
 \left\|\sup_{L}\frac1L\sum_{i<L}(J_iw(R^i x))^p\right\|_{L^{1/p}(m_B)}
 \le\frac{(2\rho^k\|w\|_1)^p}{2^{1-p}-1}.
\end{equation}
Empty suprema are zero. The same estimates hold with $\rho^k$ replaced by $\delta>0$ whenever at most $\delta|I|$ starts in each finite interval $I$ have an eligible prefix entirely inside $I$, counting departure slots.
\end{theorem}
\begin{proof}\pr{alloc}
On any finite stretch repeat the list of misses $T_{i+1}-T_i-1$ cyclically. The return ratio is the reciprocal of one plus the mean number of misses. Each start with the stated witnesses therefore has $k$ downcrossings from above $(1-a)/a$ to below $(1-b)/b$. Ivanov's inequality applied to the uniform phase bounds their number by $\rho^k$ times the length. The cyclic shift is the only measure-preserving transformation used here.

For any finite subcollection let $U$ be the union of the full prefixes and $V$ the union of the chosen subsets, using ordered occurrences even on a periodic orbit. Summing over the consecutive components of $U$ gives at most $\delta |U|$ starts. Reduce to an irredundant interval cover $(I_h)$ of $U$. Its multiplicity is at most two, since of three intervals through one point the extreme two cover the third, or one contains another. Hence
\[
 |U|\le |V|+\sum_h|I_h\setminus W_h|
 \le |V|+(\theta^{-1}-1)\sum_h|W_h|\le(2/\theta-1)|V|.
\]
Every subcollection therefore has enough destinations for demand $Q=\theta/((2-\theta)\delta)$ per start. Max-flow min-cut with capacity one at each destination gives a fractional assignment.

For the measurable assertion work in ordinary orbit segments of length $2D+1$. Include starts whose entire selected prefix through its terminal hit fits. Choose the lexicographically first feasible assignment in chronological order, a measurable choice since the internal incidence data are finite. Average the outgoing weights over all placements of the starting occurrence in the segment. For each destination, shifting the placement by the ordinary lag from its predecessor gives the very same labelled segment. Placements missing an endpoint contribute zero. Thus the averaged incoming sum is at most one. The outgoing sum tends uniformly to $Q$ where the terminal lag has a prescribed finite bound.

Take a simultaneous weak-star subsequential limit in $L^\infty(m_B)$ for the countably many weights, using separability of $L^1$. Finite incoming sums pass to the limit by nonsingularity and change of variables on the branches of the partial return map. This map is injective since the preceding visit is unique. Increase the incoming sums to the full sum and exhaust the domain by bounded terminal lags to get the row equalities. Vanishing off each assigned support passes to the limit too. Thus
\[
 \int_B\sum_i p_i(x)J_i(x)w(R^i x)\,dm_B(x)
 =\int_B w(y)\sum_i p_i(R^{-i}y)\,dm_B(y)\le \|w\|_1.
\]
Maximize the minimum cost by measurable selection over finite lists and then exhaust all choices. This gives \eqref{amount}. If $Z_\theta$ denotes the supremum over eligible prefixes of the $\lceil\theta L\rceil$th largest entry, choose those largest entries for $W$. Then $\|Z_\theta\|_1\le 2\delta\|w\|_1/\theta$. Bound the left side of \eqref{fraction} by $\sum_{h\ge1}2^{-h}\|Z_{2^{-h}}^p\|_{1/p}$ using dyadic intervals of the decreasing quantile. Summation proves the estimate.

For sharpness start at $j=0$. After each high ratio, put enough misses in the next slot to bring the total to $\lfloor (1-a)(j+1)/a\rfloor+1$, and append zero-miss slots to the first high ratio. The next terminal index is at most $j/\rho+C_{a,b}$, hence $L_k\le C'_{a,b}\rho^{-k}$. Realize the cyclic list by a finite rotation of the sphere, conjugated to put precisely the marked orbit points inside an open ball and the others outside its closure. A finite list of distinct points can be moved by flows along paths avoiding the others. On a small open set $D$ the images through one period are disjoint and the list is unchanged. Transport $1/J_i$ from $D$ to its $L_k$ marked images and put the price zero elsewhere. Its integral is $L_km_B(D)$ and all the costs from $D$ are one. This bounds the universal demand by $L_k$.
\end{proof}

With the initial virtual low, $S\ge 2k+1$ forces $k$ real pairs. If the supremum in \eqref{amount} is at least $D>0$ there except on mass $\eta$, with $\|w\|_1=1$, then for $0<z<1$,
\[
 \int_B(1-z^S)\,dm_B\le 1-z^{2k}+z^{2k}(\eta+1/D).
\]
Long waits on a wandering set can obstruct any such lower price estimate. For ordinary times on a set $A$ with disjoint forward images and chosen windows of size $l(x)$, one has
$\int_A(l(x)/Q)S_Q\,dm\le\|w\|_1$,
since the cheapest fraction costs at most that fraction of the total and the images are disjoint.

\subsection*{Ordinary time}
Write $\mu_n(x)=n^{-1}\sum_{i<n}\delta_{f^ix}$ with indices starting at zero. For a continuous observable $\phi$ let $l,u$ be its extreme integrals over invariant probabilities of $f$. If $l\le a<b\le u$, take
\[
 \frac{(a-l)(u-b)}{(b-l)(u-a)}<r<1.
\]
For every nearby map use ordinary times on $M$ and require $k$ strict low-to-high pairs witnessed at lengths above a common $n_0$. Then Theorem~\ref{alloc} applies with $\delta=r^{k-1}$, or $r^k$ if there is one more low at the end.

Indeed, for $l'<l$ and $u'>u$, compactness of empirical limits places all averages of a sufficiently large fixed length $q$ strictly between $l'$ and $u'$, also nearby. Subtract $l'$ and divide by $u'-l'$ to obtain values $v_i\in(0,1)$ of the rescaled sliding averages. Averaging over $n$ starts before rescaling costs at most $2q\|\phi\|_\infty/n$ in boundary error. Choose $l',u'$ close enough and $n_0$ large enough that the witnesses give low and high thresholds $a',b'$ for $v$ with odds ratio below $r$ and fixed positive slack even after deleting any fraction of the first term.

Give slot $i$ duration $v_i$ and value $(1-v_i)/v_i$. A mean over whole slots is the reciprocal of the original mean minus one. Every point of a witnessing first slot therefore sees $k$ downcrossings. Approximate durations by rationals keeping the slot integrals fixed, subdivide into equal ticks and apply the cyclic counting proof above. Slack makes the count valid uniformly over fractional deletions. The total $v$-duration of the starts is at most $r^k$ times the total duration. Exchanging $v$ and $1-v$ gives $k-1$ downcrossings at the same odds ratio, or $k$ with the last low. Add the two inequalities.

\subsection*{Alternations and observations of the future}
For probabilities $\mu,\nu$ put
\[
 C(\mu,\nu)=\inf\{c\ge1:\mu\le c\nu\},\qquad
 d_H(\mu,\nu)=\log C(\mu,\nu)+\log C(\nu,\mu),
\]
allowing infinity. To observe an orbit fix a countable dense list $v_l$ of positive Lipschitz functions in the strictly positive continuous functions, $c_l=1+\|v_l\|_\infty+\operatorname{Lip}(v_l)$ and $0<\epsilon\le1/4$. At each state $y$ independently choose $l\ge1$ with probability $2^{-l}$ and a bit with conditional probability $1/2+\epsilon v_l(y)/c_l$ of one. Write $P_x$ for the future string law from $x$, $\pi=\int P_x\,dm(x)$ and $\sigma$ for the shift. Set
\[
 r=\frac{d\sigma_*\pi}{d\pi},\qquad h(x)=\int\log r\,dP_x,\qquad
 H_i(x)=\sum_{j=1}^i h(f^jx).
\]
By change of variables $r$ is the conditional expectation of $|\det D f^{-1}(X)|$ given the string, for $X\sim m$. Use a Borel version bounded everywhere between the two extrema of that Jacobian.

\begin{theorem}\label{hilbert}
For a fixed diffeomorphism and almost every $x$, simultaneously for all
$m_1<n_1<m_2<n_2<\cdots$ with $\mu_{m_k}\to\mu\ne\nu\leftarrow\mu_{n_k}$ and every $0<p<1$,
\begin{equation}\label{projective}
 \liminf_k-\frac1{pk}\log\left(\sup_{N\ge n_k}\frac1N\sum_{i<N}Z_i^p\right)
 \ge d_H(\mu,\nu).
\end{equation}
One may take $Z_i=|\det D_x f^i|w(f^i x)$ for any one fixed nonnegative integrable $w$, or $Z_i=e^{-H_i(x)}$ for any one fixed observation above. For $s\ge0$, $t>0$, $s+t<d_H$, eventually in every such prefix fewer than $Ne^{-sk}$ entries exceed $e^{-tk}$. In every subset of size at least $Ne^{-sk}$ at least $\lfloor e^{tk}\rfloor$ entries are at most $e^{-tk}$. The distance is infinite for distinct ergodic limits.
\end{theorem}
\begin{proof}\pr{hilbert}
The time bounds $\liminf n_k/m_k\ge C(\mu,\nu)$ and $\liminf m_{k+1}/n_k\ge C(\nu,\mu)$ follow from nested sums tested on nonnegative continuous functions. By regularity $C(\mu,\nu)=\sup_v\mu(v)/\nu(v)$ over our list. Fix two probes $v,u$ and rational thresholds
\[
 \nu(v)/\nu(u)<A<A'<B'<B<\mu(v)/\mu(u).
\]
In a ratio of the two sums, $k$ downcrossings from above $B$ to below $A$ at sufficiently long lengths give the counting proportion
$\delta_k=(\max u/\min u)(A'/B')^k$. Use durations $u$ and integrals $v$ as above, allowing deletion from the first slot. For Jacobians, \eqref{fraction} and Markov's inequality bound the supremum of the $p$th means on all qualifying prefixes by $C_p(k^2\delta_k\|w\|_1)^p$ outside mass $k^{-2}$. We prove the corresponding bound for observations before taking limits.

\emph{A finite estimate with one map per orbit.}
Draw $g$ from any law $\eta$ with $\big|\log|\det Dg^{-1}|\big|\le D$ uniformly, independently of $x\sim m$. Pool word probabilities over the maps and starts. Write $\pi_l$ for the law of the first $l$ letters, $\pi_l^+$ for their law starting one step later, $r_l=\pi_l^+/\pi_l$ and $h_l(g,x)=\mathbb E_{P_{g,x}}\log r_l$. All ratios lie in $[e^{-D},e^D]$. For a fixed large block size $a$, let $m'$ range uniformly over $R$ levels from $N+a$ to $M=N+a+R-1$, where $R\ge N$. Put
\[
 H_{i,N}(g,x)=\frac1R\sum_{m'=N+a}^M\sum_{j=1}^i h_{m'-j}(g,g^jx).
\]
Call a prefix eligible if it witnesses the $k$ deterministic crossings of $[A,B]$ at lengths at least $k^2$. We claim, with a constant independent of $k,N,R,\eta$,
\begin{equation}\label{pooled}
 \int\sup_{\substack{L\le N\\ L\text{ eligible}}}
 \left(\frac1L\sum_{i<L}e^{-pH_{i,N}}\right)^{1/p}\,d\eta\,dm
 \le C_p(A'/B')^k .
\end{equation}

At each level $l$ from $a$ to $M$ sample a suffix with law $\pi_l$ and prepend letters to reach length $M$. To extend a word $w$ of length $d$ use the kernel $\pi_{d+1}(bw)/\pi_d^+(w)$ for letter $b$. Denote the resulting law by $\widehat\pi_l$. For a full word $z$ with suffixes $z_d$, cancellation of common kernels gives
\[
 J_{i,l}(z)=\frac{\widehat\pi_{l-i}(z)}{\widehat\pi_l(z)}
             =\prod_{j=1}^i r_{l-j}(z_{l-j})^{-1}.
\]
For fixed $z$ apply the finite assignment proof down the ordered levels, using only the $R$ starting levels. Each level carries weight $\widehat\pi_l(z)/R$. Multiplication by $J_{i,l}$ pays the destination weight. Total weight over all words and levels is at most two. Hence for any observed prefix test of counting proportion $\delta$,
\[
 \left\|\sup_{L\le N\ {\rm passing}}\frac1L\sum_{i<L}J_{i,m'}^p\right\|_{1/p}
 \le (4\delta)^p/(2^{1-p}-1)
\]
by the same quantile estimate, including all prefixes with $\delta=1$.

For $v=v_l$ the reading $2^lc_l1_{\{\text{index}=l\}}(\text{bit}-1/2)/\epsilon$ has conditional mean $v$. Average over $a$ consecutive letters and clip to $[\min v,\max v]$. Denote this function by $V$ and its counterpart for $u$ by $U$. Its conditional expectation differs from the true block mean by $O(a^{-1/2})$ by independence and clipping. Averaging the true block means over $d$ starts costs a further $O(a/d)$. For fixed accuracy the conditional deviation probability for the observed average is $O(e^{-c d})$ by Hoeffding's inequality in each residue modulo $a$, since the blocks there are independent. Choose $a$ large, then sum over $d\ge k^2$. For large $k$, outside conditional probability $O(e^{-c' k^2})$ every eligible prefix passes the observed ratio test with thresholds strictly inside $[A,B]$ and strictly enclosing $[A',B']$. All the blocks fit. Thus $\delta=\delta_k$ applies to this test including fractional first slots, using the realized numerical lists.

Average over the starting levels and the observations conditional on $(g,x)$. The mean of $\log J_{i,m'}$ is $-H_{i,N}$. Jensen bounds the supremum of the deterministic $p$th means by the conditional expectation of the supremum for the ratios. On the good event take the observed prefix test. On the exceptional event choose $p<q<1$ and use every prefix. Conditional H\"older and monotonicity of power means bound this latter contribution in $L^{1/p}$ by
\[
 (Ce^{-c'k^2})^{1-p/q}
 \left(4^q/(2^{1-q}-1)\right)^{p/q}.
\]
The good contribution has norm $O_p(\delta_k^p)$ by conditional contraction. Raising to $1/p$ proves \eqref{pooled}, using all prefixes for the finitely many small $k$.

In particular for $R=N^2$ one may use the \emph{same} continuous function $R^{-1}\sum_{l=N+a}^M h_l$ at each position in $H_{i,N}$, at a factor $e^D$ in \eqref{pooled}. Shifting the levels by $j$ costs at most $2Dj/R$, whose sum for $i<N$ is at most $D$. Continuity follows by truncating the letter indices, whose tails are uniform. For $R=N$ only string probabilities through length $2N+a$ are needed.

\emph{Passage to the empirical limits.}
For a single map, the finite density ratios are the conditional expectations of $r$ on increasing cylinders. They converge $\pi$-almost surely by martingale convergence. Boundedness of their logarithms, disintegration and nonsingularity give $H_{i,N}\to H_i$ for each fixed $i$ at almost every start. Apply Fatou first with any finite list of eligible lengths, then exhaust the lengths. The Markov estimate now holds as for the Jacobians. Use summability for all rational choices and the countable probes before choosing the limiting pair. Deleting lengths below $k^2$ discards only $O(\log k)$ pairs by the deterministic time bounds, since $d_H>0$. The remaining count has a smaller required cutoff. Optimize $\log(B'/A')$ over both probes and the thresholds to obtain \eqref{projective}, using power means to pass from rational to arbitrary $p$. Distinct ergodic probabilities are mutually singular. For the fraction assertion choose $s'>s$ and $d<d_H$ with $p(d-t)>s'$ for some $p<1$. Markov gives the bound $e^{-s'k}$ on the fraction. The time bounds give $N(e^{-sk}-e^{-s'k})\ge e^{tk}$ eventually, as required.
\end{proof}

On exponentially contracting arcs the observation version has bounded distortion even in the cumulative sums. The sum of squared differences of square roots of the one-step probabilities is at most $C\epsilon^2\dist(x,y)^2$ since the bit probabilities are at least $1/4$. Affinities multiply over independent steps, so Cauchy--Schwarz on finite strings and passage to cylinders give
\[
 \|P_x-P_y\|_{\rm TV}\le C\epsilon
              \left(\sum_{i\ge0}\dist(f^ix,f^iy)^2\right)^{1/2}.
\]
If the distances are at most $C_0 e^{-\beta i}\dist(x,y)$, sum this inequality at successive states against the bounded log density. It gives $\sup_i|H_i(x)-H_i(y)|\le C'\epsilon\dist(x,y)$. The estimate transfers along the arc. It gives no bound on the relative masses of different arcs.
\section{Derivative growth across recurrent visits}
The preceding bounds apply to each map. We turn to a law of perturbations inside any given open set. Its estimates will be transferred to the full topology on finite ranges. At a stopping time which may be infinite we keep the new starts of Theorem~\ref{flux} in the bound.
On a closed Riemannian manifold $M$ write $m$ for normalized volume, $x_i=f^i x$ and
\[
 A_l(a,b)=\log\|\wedge^l D_{x_a} f^{b-a}\|,\qquad
 0\le a\le b,\quad 1\le l\le d=\dim M .
\]
Mark times $S=\{i_1<\dots<i_k\}\subset[0,n)$ and put $i_{k+1}=n$. Remove these $k$ steps, retaining the complete derivative on every intervening interval, including the first and last. Empty intervals contribute zero. Write
\[
 B_l(S)= A_l(0,i_1)+\sum_{a=1}^k A_l(i_a+1,i_{a+1}),
 \qquad B_l(\varnothing)= A_l(0,n).
\]
For $i=i_a$ define the isolation distance and its logarithmic depth
\[
 d_i=\min\left(\{1\}\cup
 \{\dist(x_i,x_t):0\le t<i_{a+1},\ t\ne i\}\right),
 \qquad z_i=\log(1/d_i).
\]
The cost at a repeated input is infinite. The next mark ends the interval of comparison. A return later than this interval can be arbitrarily close.

\begin{figure}[!ht]\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,>=latex]
\fill[ink!4,rounded corners] (0,0) rectangle (15.8,6.85);
\node[ink,anchor=west] at (.31,6.42){\bfseries Fixing the orbit leaves room to change a derivative};
\draw[ink!25] (.4,6.02)--(15.4,6.02);
\foreach \i in {0,...,13}{
 \pgfmathsetmacro{\xx}{1.0+\i*1.05}
 \ifnum\i<10\fill[sea] (\xx,5.06) circle (.085);\else\draw[ink!55] (\xx,5.06) circle (.085);\fi}
\draw[sea,thick,->] (.94,5.06)--(6.05,5.06);
\draw[sea,thick,->] (7.3,5.06)--(11.3,5.06);
\draw[fire,very thick,->] (6.25,5.06)--(7.23,5.06);
\draw[fire,very thick,->] (11.5,5.06)--(12.48,5.06);
\node[sea] at (3.37,5.55){past};
\node[fire] at (6.25,5.55){$i$};
\node[sea] at (9.2,5.55){next piece};
\node[fire] at (11.5,5.55){$i_{a+1}$};
\node[ink!70] at (13.84,5.55){later};
\draw[ink!30] (.4,4.46)--(15.4,4.46);
\draw[sea,thick] (3.6,2.26) circle (1.46);
\foreach \x/\y in {1.1/2.1,2/3.8,5.39/3.12,5.8/1.1,1.96/.79,3.6/2.26,3.6/3.72}{\fill[sea] (\x,\y) circle (.09);}
\draw[fire,->] (3.6,2.29)--(3.6,3.63) node[midway,left]{$d_i$};
\draw[ink!65] (4.21,1.87) circle (.09);
\node[ink!75,anchor=west] at (4.44,1.76){later};
\node[sea] at (3.36,1.97){$x_i$};
\draw[ink!50,->] (7.39,2.29)--(14.91,2.29);
\draw[fire,very thick] (7.45,2.29)--(8.66,2.29) .. controls (9.63,2.29) and (9.82,1.14) .. (10.44,1.72)--(11.68,2.86)..controls (12.3,3.44) and (12.49,2.29)..(13.46,2.29)--(14.81,2.29);
\fill[ink] (11.06,2.29) circle (.077);
\node[ink] at (11.08,3.81){A perturbation vanishing at $x_i$};
\node[ink] at (11.1,.91){slope of order $d_i^{r-1}$ up to logarithms};
\node[ink,font=\footnotesize] at (7.88,.31){Filled points constrain the field values. A later return inside the ball imposes no condition at this step.};
\end{tikzpicture}
\caption{The lower left diagram is in space. The graph at right is a scalar component at $x_i$. Its independent slope changes the product across the first red step. The next red step will be treated with a longer list of positions.}\label{fig}
\end{figure}

Fix any nonnegative continuous nondecreasing $W$ with $W(t)/t\to\infty$. Define
\[
 R_n=\max_{S\subset[0,n)}
 \left(B_1(S)-\sum_{i\in S}W(z_i)\right).
\]
Here $A_l(a,b)$ has two time arguments and denotes log growth, while $A_n(w)$ still denotes a word average. The probability on smooth maps below is specified in Section~\ref{condition}. It can be placed inside any nonempty open subset of the full space.
\begin{theorem}\label{surface}
On a closed surface, for almost every map of this family and almost every initial point,
\[
 \limsup_{n\to\infty} R_n/n=\limsup_{n\to\infty} A_1(0,n)/n .
\]
Where this value is positive, almost every point has time averages for all continuous functions. Its limiting probability is an ergodic SRB measure of positive entropy.

Prescribe \emph{any} function $F(N)\ge N$ with finite integer values. For generic maps in $\mathrm{Diff}^\infty(M)$ there are common ranges $[N_j,F(N_j)]$, $N_j\to\infty$, on whose union the same assertion holds, with both upper limits taken there.
\end{theorem}
For instance a collection of stays with common exponential expansion covering all but $o(n)$ times suffices if the intervening steps can be marked at total cost $o(n)$. One may also leave intervening segments unmarked as separate pieces of total length $o(n)$, marking their ends. With polynomial isolation $d_i\ge n^{-C}$ and $W(t)=t\log(2+t)$ this allows $o(n/(\log n\log\log n))$ marks. No separation between different future itineraries is required.

\subsection*{An exponential bound in initial volume}
For finite integers $r\ge1$ set $W_r(t)=(r-1)t+7\log(2+t)$ and put $W_\infty=W$. In a subinterval $[a,b)\subset[0,n)$ start $B_l(S)$ at $a$ and end it at $b$, using $b$ in place of the terminal index $n$. Compute the isolation distances still starting from time zero. Write
\[
 D_n=\max_{a,b,l,S}\left(B_l(S)-A_l(a,b)-l\sum_{i\in S} W_r(z_i)\right)
\]
with $S\subset[a,b)$ and $1\le l\le d$. Thus $0\le R_n-A_1(0,n)\le D_n$ in the smooth case.
\begin{theorem}\label{bound}
In every nonempty open subset of $\mathrm{Diff}^r(M)$ there is a probability on maps such that for any initial region $E$, $n\ge1$ and $t\ge0$,
\[
 \mathbb E\,m\{x\in E:D_n(x)>t\}\le
      m(E)\exp\{c(n)-t/2\}.
\]
Here $c(n)=o(n)$, and for $r=\infty$ one has $c(n)=o(n^\epsilon)$ for every $\epsilon>0$. In particular for almost every such map and almost every $x$ one has $D_n=o(n)$, and $D_n=o(n^\epsilon)$ for every $\epsilon>0$ in the smooth case. For every prescribed $F$ as in Theorem~\ref{surface}, these last conclusions hold generically on common ranges in the full stated topology.
\end{theorem}

\section{Conditioning on the positions of the orbit}\label{condition}
Fix a smooth centre $f_0$ in the open set. A random section $H$ of $f_0^*TM$ defines $f(y)=\exp_{f_0(y)}H(y)$. Start with the unrestricted field. At the end restrict to a positive-probability ball $G$ about zero in the finitely many norms required by the open set, including $C^1$. Choose it so small that the vector differential of the exponential is uniformly invertible at the evaluations.

Use fixed charts and local frames with bounded-overlap grids at radii $u=2^{-m}$ for all sufficiently large integers $m$. At each scale take $O(u^{-d})$ cutoffs with derivatives of order $a$ bounded by $C_a u^{-a}$, supported in balls of radius $C_0u$ and equal to one on smaller balls covering $M$. In local coordinates $z$ around a grid centre $z_0$ put under each cutoff the field
\[
 \gamma u\, b_m\left(Z+L\frac{z-z_0}{u}\right).
\]
All entries of $Z\in\mathbb R^d$ and $L\in\mathbb R^{d\times d}$ are independent standard normals over all sites and scales. Sum these fields in the bundle. Define
\[
 \widetilde W_r(t)=
 \begin{cases}
 (r-1)t+3\log(2+t),& r<\infty,\\
 W(t)/2,&r=\infty ,
 \end{cases}
 \qquad b_m=\exp\{-\widetilde W_r((m\log2-C_1)_+)\}.
\]
Take $C_1$ large enough that for the largest available radius with $4C_0u<d_i$ one has $m\log 2-C_1\le z_i$. This includes the coarsest scale. The largest absolute Gaussian at scale $m$ is eventually at most $m$ almost surely by the Gaussian tail. Thus the series converges in $C^r$, in all finite orders for the smooth choice, and $G$ has probability tending to one as $\gamma\downarrow0$. All smallness restrictions will be imposed after the estimates.

\begin{lemma}\label{gauss}
Start at fixed $x$ and expose the raw field values at the successive inputs $x_0,\ldots,x_{b-1}$. Expose also their field derivatives except at $x_i$, $0\le i<b$. If $x_i$ is isolated in this list, the conditional distribution of $Df(x_i)$ in orthonormal frames, whenever $H(x_i)$ is in the small chart, is Gaussian with covariance at least
\[
 c^2\exp(-2\widetilde W_r(z_i))\,\mathrm{Id}_{d^2}.
\]
Here $d_i$ uses the list through $b-1$ and the conditional statement uses the unrestricted law.
\end{lemma}
\begin{proof}\pr{gauss}
The input at each step is determined by values already exposed. Given these, the next evaluation is a linear Gaussian observation at a known point. Thus the conditional mean updates by orthogonal projection and the covariance comes from the common kernel of the evaluation functionals on the square-summable coefficient space. Formally this follows by induction for conditional characteristic functions of finite lists of extra evaluations. For a location measurable from earlier values, approximate it in charts by simple locations. The field is continuous and the evaluation vectors vary continuously in the coefficient norm. The conditional characteristic functions therefore pass to the limit by bounded convergence. At each fixed history regression allows redundant observations by projection onto their span. After revealing the values, the derivative observations are ordinary linear observations. Exposing raw field values avoids having to invert the exponential outside $G$.

At the selected scale use a plateau containing $x_i$. Its support misses the other exposed inputs. Vary $L$ by $U$, changing $Z$ by $-U(z(x_i)-z_0)/u$. This costs at most $C\|U\|_F$ in coefficient norm and belongs to the common kernel. It changes the derivative by $\gamma b_m U$ in the local coordinates. Frame derivatives contribute zero because the value variation vanishes. The coordinate changes and the vector differential of the exponential have bounded inverses. Thus the projected derivative map has a right inverse of norm at most $C/(\gamma b_m)$, which proves the bound.
\end{proof}

\subsection*{Successive products}\label{prod}
\begin{proof}[Proof of Theorem~\ref{bound}]\pr{bound}
At one joining step $BDA$ the two outside products $A,B$ are known, and $D$ has the conditional distribution of Lemma~\ref{gauss}. Set $\sigma=c\exp(-\widetilde W_r(z_i))$ with $c\le1$. Conditional on a further independent Gaussian summand, $D$ is a fixed matrix plus $\sigma$ times a standard Gaussian matrix, by subtracting $\sigma^2\mathrm{Id}$ from its covariance. Let $V,U$ have orthonormal columns spanning the leading $l$ left singular space of $A$ and right singular space of $B$ respectively. Evaluating on a maximizing exterior input for $A$ and projecting onto the maximizing output of $B$ gives
\[
 \frac{\|\wedge^l(BDA)\|}{\|\wedge^l B\|\,\|\wedge^l A\|}
       \ge |\det(U^*DV)|.
\]
The compressed noise again has independent standard entries before scaling. For any fixed $l$ by $l$ matrix $T$ and standard Gaussian matrix $Z$,
\[
 \mathbb E|\det(T+Z)|^{-1/2}\le C^l .
\]
Indeed use Gram--Schmidt on the columns. Given the preceding columns the distance of the next one to their span dominates the absolute projection on one normal. A shifted scalar standard normal has uniformly bounded negative half moment by integrating on $[-1,1]$ with its bounded density and using one outside. Iterate. Consequently for the joining loss
\[
 L=\log\|\wedge^l B\|+\log\|\wedge^l A\|-\log\|\wedge^l(BDA)\|
\]
the conditional expectation of $\exp((L-l\widetilde W_r(z_i))/2)$ is bounded by a fixed $C_2$.

For fixed $S$ in $[a,b)$, use at mark $i=i_j$ the prefix $[a,i)$ as $A$, and the piece $[i+1,i_{j+1})$ as $B$. The losses telescope to $B_l(S)-A_l(a,b)$. For the last factor condition on all field values through input $b-1$ and all derivatives there except the last marked derivative. All earlier factors, \emph{including their distances}, are measurable in this conditioning. Remove the last factor, then use the shorter conditioning for the preceding one. In particular a return after the following piece does not cost anything at the mark under consideration.

Truncate each nonnegative factor to zero unless its two outside products are invertible, the marked input is isolated and its raw value is in the small chart. These conditions are known before the remaining derivative is exposed. A singular remaining derivative has conditional probability zero there. All truncations agree with the desired factors on $G$ at finite costs. This proves
\[
 \mathbb E\left[1_G\exp\left(\tfrac12
 \big[B_l(S)-A_l(a,b)-l\textstyle\sum_{i\in S}\widetilde W_r(z_i)\big]\right)\right]
 \le C_2^k .
\]

\emph{Paying for all the choices.}
Let $w=W_r-\widetilde W_r$. There are at most $C_M e^{dR}$ marked inputs with $z_i\le R$, since every such input is separated from all earlier ones by at least $e^{-R}$. Take $R_k=(\log k)/(2d)$ for $k\ge1$. At least $k/2$ marks have depth greater than $R_k$ for all large $k$. A union bound over intervals, exterior powers and choices of $S$ shows that the exponential moment of $D_n/2$ under the restricted law is at most
\[
 C(n+1)^2\left(1+\sum_{k=1}^n
       \binom nk C_3^k\exp(-k w(R_k)/4)\right)
\]
with a larger constant for the finitely many small $k$. This holds at each fixed initial point. For finite $r$, $w(R_k)\to\infty$. For $k\ge\delta n$ the summands are eventually at most one by $\binom nk\le(en/k)^k$. For $k<\delta n$ their logarithms are bounded by $n\delta\log(e C_3/\delta)$ for $C_3\ge1$. Let $\delta\downarrow0$. For $r=\infty$ we have $w(R_k)/\log k\to\infty$. For any $0<\epsilon<1$, terms with $k\ge n^{\epsilon/2}$ are eventually at most one. All other terms have log bounded by $O(n^{\epsilon/2}\log n)$. Taking logarithms of the whole bound gives the asserted $c(n)$ in either case.

Markov's inequality and integration in $x$ give the theorem's estimate, also with an arbitrary nonnegative integrable initial density in place of $1_E$. The exceptional probabilities are summable at thresholds $n/h$ for fixed integers $h\ge1$, and in the smooth case even at $n^{1/h}$. Apply Fubini and Borel--Cantelli.

\emph{The range quantifier.}
Use the closed finite test
\begin{equation}\label{closed}
 D_n\ge n/h\quad(r<\infty),\qquad D_n\ge n^{1/h}\quad(r=\infty).
\end{equation}
It is closed in the map and point by continuity at finite costs and divergence of the cost at zero distance. Its volume on a finite union of horizons is upper semicontinuous. For each $h$ the union over $N\ge h$ of the open conditions that the test occurs in $[N,F(N)]$ on volume less than $2^{-h}$ is dense. Indeed in every open set use the probability above and the summable estimate, taking $N$ large enough even for the whole tail. Intersect the open dense sets and use summability of the exceptional volumes. The selected $N$ tend to infinity and an increasing subsequence suffices.
\end{proof}
\begin{proof}[Proof of Theorem~\ref{surface}]\pr{surface}
Apply Theorem~\ref{bound} to $0\le R_n-A_1(0,n)\le D_n$ and use Burguet's Theorem~1 \cite{B} for positive upper exponent on a smooth closed surface.
\end{proof}

\section{Landing probabilities and switching on a surface}
A second estimate uses the value at a visit. It works before the future itinerary is known. In particular the sets aimed at in this estimate can contain \emph{all} the possible continuations. We give both the estimate and its application to the uniform-volume question.

\subsection*{A bound at successive visits}
In a relatively compact input patch $Q$ perturb the map in a slightly larger patch using the same field with a cutoff equal to one on $Q$. The map off the larger patch stays fixed. The patch can also be the whole manifold without cutoff. Use this latter choice whenever the derivative estimate of Theorem~\ref{bound} is also required at arbitrary points. At a visit $i$ to $Q$, before exposing $H(x_i)$, put
\[
 \delta_i=\min(\{1\}\cup\{\dist(x_i,x_t):0\le t<i\}),\quad
 z_i^-=\log(1/\delta_i),\qquad V_r(t)=t+W_r(t).
\]
A fixed measurable rule can select any strictly increasing sequence of visit times by looking at the past, including $x_i$ and the known map on the fixed region. At the selected time let $T_i(l)$ be measurable target sets for the next image chosen from the same information, nested as $l\in\mathbb N$ increases, with $m(T_i(l))\le C_0 e^{-\alpha l}$, $\alpha>0$. Write $L_i$ for the largest attained level, zero if none, allowing infinity. Give a repeated input score zero.

\begin{theorem}\label{landing}
With one random perturbation, the expected initial mass for which some prefix of $p\ge1$ selected visits satisfies
\[
 \sum_{i\text{ in prefix}}
    \big(\alpha L_i-d V_r(z_i^-)\big)^+ > C p + t
\]
is at most $C e^{-t/2}$. The constants may depend on the patch, the perturbation size and the target bounds. In particular the total excess is almost surely $O_x(p+1)$ at almost every start, simultaneously over prefixes of the specified rule.
\end{theorem}
\begin{proof}\pr{landing}
The constant term on the grid plateau alone is independent of every earlier evaluation in the regression sense of Lemma~\ref{gauss}. The conditional covariance before exposing the new value is at least $c e^{-2V_r(z_i^-)}\mathrm{Id}$, since $u$ is comparable to $\delta_i$. Expose raw field values, including those in the cutoff collar. On the small exponential chart the conditional landing probability in the target, restricted to a small current field value, is at most
\[
 \min\{1,C'\exp(d V_r(z_i^-)-\alpha l)\}.
\]
This uses the upper bound on Gaussian density and the bounded inverse coordinate Jacobian alone. Thus the conditional exponential moment at exponent $1/2$ of the positive excess, truncated to the small chart, is uniformly bounded by $C_4$. The same conditional statement holds at a selected visit by summing over its possible times. Iteration up to the $p$th selected time costs at most $C_4^p$ with the indicator of reaching that time, by dropping the requirement of a later selection at each backward step. Sum the Markov bounds over $p$, choosing $C>2\log C_4+2$, integrate in $x$ and divide by $\Pr(G)$. There is no independence assumption on different starting points or on the selection of the next site.
\end{proof}

For example, consider disjoint hyperbolic strips in a surface chart as in an affine full horseshoe, with a fixed transverse gap and its smooth continuations. Put $Q$ in the departure gap and take $T_i(l)$ to be the union of all strips of depth $l$ for the unchanged branches. The target bound follows from a fixed fractional removal. On each vertical fibre inverse branch distortion is bounded independently of word length by contraction of the mixed coordinates from the two ends and the summable slope errors. Each child subdivision therefore removes at least a fixed fraction $\tau>0$ of the parent length, namely a fixed initial omitted fraction divided by the distortion bound. Integrate in the first coordinate and take $\alpha=-\log(1-\tau)$. A fixed smooth flight with bounded inverse Jacobian can be included by pulling back the targets. Thus for any chosen subsequence of visits selected from the past, a divergent average length of the following stays at distinct inputs requires the sum of the previous-return costs to grow at least in the proportion in Theorem~\ref{landing}. The statement allows repeated visits in any order, and the bound on positive parts prevents one expensive recurrence from paying for an unrelated long stay.

\subsection*{Uniform exclusion on common ranges}
Use the ball and the switch count of Section~1, now on a smooth surface. Write $S_\infty=S$. The maximum $R_n$ includes the uncut product.
\begin{theorem}\label{clock}
For generic smooth maps on a closed surface, with common ranges as in Theorem~\ref{surface}, almost every historic point satisfies
\begin{equation}\label{restr}
 \limsup_{\substack{n\to\infty\\n\ {\rm in\ the\ ranges}}}R_n/n\le0 .
\end{equation}
There is also a uniform initial-volume version. Fix any open set, $\eta,\tau>0$, and any lower bound on $N$. There exist a nonempty open subset, $N$ above that bound, and a finite $s$ such that at \emph{every} map in the subset and for all $L$,
\[
 m_B\{S_L\ge s,\quad R_n\ge 2\tau n
            \text{ for some }N\le n\le F(N)\}<\eta
\]
and $L$ can be replaced by infinity. The same assertion holds with a fixed finite list of positive-volume initial regions and their own continuous observables and switching thresholds, with one common map neighbourhood. For this version read the low and high letters at ordinary times using the averages of the chosen continuous functions.
\end{theorem}
\begin{proof}\pr{clock}
The common ranges from \eqref{closed} give $R_n\le A_1(0,n)+o(n)$ there. Apply Burguet's theorem to get \eqref{restr}.

At generic maps almost every point with convergent empirical probabilities has a limit charging no mass to $\partial B$, as proved independently in Section~\ref{end}.

For any positive rational $v$, the function
\[
 f\longmapsto m_B\{S_\infty\ge s,\quad
                  A_1(0,n)>v n\text{ for some }n\ge M\}
\]
is lower semicontinuous. Each witness lasts through finite time, and the finitely many ball tests are locally constant at almost every initial point, by nonsingularity. Use Fatou's lemma. Take simultaneous continuity points for all $s,M,v$. At such a generic map, increasing $s,M$ to infinity gives limit zero, since positive upper exponent implies convergence of the empirical probabilities almost everywhere, hence convergence of the ball frequencies by the boundary argument. At the positive return $T_j$ the frequency over times $1,\ldots,T_j$ is $j/T_j$. Thus it cannot switch infinitely often.

Choose $v<\tau$. In a nonempty open subset the displayed volume is below $\eta/2$ for some fixed $s,M$ by continuity. Inside that open subset apply the dense open estimate for \eqref{closed}, choosing $N\ge M$ as large as required, with $1/h<\tau$ and $2^{-h}<\eta m(B)/2$. This accounts for the points with $A_1(0,n)\le v n$ at a witnessing time. Adding the two volumes proves the asserted bound throughout the smaller open set. With continuous observations omit the boundary step. Intersect the finitely many continuity conditions and use a common large cutoff before applying \eqref{closed}.
\end{proof}

\subsection*{Which of the long itineraries survive the volume test?}
Here is an application in which it is unnecessary to know whether a later perturbation can put a disc in a periodic basin. Suppose a sequence of marked departures has gaps of order $j^6$ at departure $j$ and the intervening products have log norm at least $\beta$ times their lengths up to errors $o(j^6)$, with $\beta>0$. Suppose also that the departure at $j$ is separated by at least $\exp(-Cj(1+\log j)^2)$ from all earlier inputs and those in the next piece. Subsequent returns may go inside this radius. Take $W(t)=t^2$. Through $p$ departures the cost is $O(p^3(1+\log p)^4)$, while elapsed time has order $p^7$. At intermediate times the incomplete piece can cost at most $O(p^6)$ by the inverse derivative bound. Thus $\liminf R_n/n\ge\beta$.

Consequently, at generic smooth surface maps almost every point with such an itinerary has time averages and a positive upper exponent. This excludes positive volume both for divergent statistics of this form and for a basin with these itineraries and zero singular rates. The conclusion allows an arbitrary finite change of the initial phase by applying the result at every finite shift using nonsingularity. More generally one only needs the summed cost and discarded time to be sublinear and the retained expansion to have positive lower rate. In particular a proof of persistence by copying arbitrarily many such itineraries with uniform bounds at all sufficiently late times encounters the uniform estimate in Theorem~\ref{clock}. Neither the cardinality of the collection of itineraries nor their total number of contacts enters that estimate.

\section{Stopping at a crossing without a time bound}\label{optional}
One can avoid any dependence on the elapsed time in the exponential estimate. The trade is in the isolation distance. Compute it now using \emph{all} inputs $x_0,\ldots,x_{n-1}$ at the chosen horizon, also those beyond the next mark. Write $\widehat z_i(n)$ for the resulting depth. In the smooth case keep $W$ unchanged. For a finite integer $r$ put $\widehat W_r(t)=W_r(t)+(2d+1)t$, and write $\widehat W_\infty=W$. Define
\[
 \widehat D_l(a,b;n)=\max_{S\subset[a,b)}
 \left(B_l(S)-A_l(a,b)-l\sum_{i\in S}\widehat W_r(\widehat z_i(n))\right)
\]
with pieces in $[a,b)$. An observer can see the positions, including $x_n$, and choose the interval, or choose a probability distribution on intervals. A stopping time below may be infinite. It must be decided by positions through the time in question. In particular one may stop at the first completion of any prescribed number of return-frequency switches.

\begin{theorem}\label{stop}
For the global law of Theorem~\ref{bound}, any such stopping time $T$ and any choice of $a,b,l$ from the positions at the stop, with $0\le a\le b\le T$,
\[
 \mathbb E\,m\{x\in E:T<\infty,\ \widehat D_l(a,b;T)>t\}
 \le C m(E)e^{-t/2}.
\]
The constant is independent of the rule. More generally, at the stop one may assign weights $p_{abl}$ to all intervals and exterior powers with total at most one, using the same information. The bound holds for the maximum of $\widehat D_l(a,b;T)+2\log p_{abl}$, with zero weights ignored.

For the landing rule of Theorem~\ref{landing}, using its global or local law as appropriate, in the smooth case there is also a finite exponential moment for the \emph{total} landing excess of Theorem~\ref{landing} through all visits. More precisely, writing $Y_i=(\alpha L_i-d V_\infty(z_i^-))^+$, one has
\[
 \mathbb E \int_E\exp\left(\tfrac12\sum_{i\ {\rm selected}}Y_i\right)\,dm
     \le C m(E) .
\]
For finite $r$ this holds with $V_r(t)$ replaced by $V_r(t)+2t$.
\end{theorem}
\begin{proof}\pr{stop}
At a fixed $n$ condition just on the raw values through input $n-1$. This determines the decision to stop at $n$. The projection argument in Lemma~\ref{gauss} still works if all but one of the derivatives are then exposed. For a fixed set of marks integrate the derivative factors from last to first as in Section~\ref{condition}, keeping the entire list of values fixed throughout. Earlier factors depend only on the earlier derivatives and the known positions. Use the same truncations. The resulting conditional moment with the indicator of $G$ is at most
\[
 \prod_{i\in S} C_2\exp\{-l(\widehat W_r-\widetilde W_r)(\widehat z_i(n))/2\}.
\]
This inequality is under the unrestricted Gaussian law. We use the indicator only on the left, dropping it before integration against the successive conditional derivatives.

There are at most $C_M e^{d(j+1)}$ inputs of depth in $[j,j+1)$ by separation. The sum of the individual factors over the whole list is bounded independently of the list length, since $(\widehat W_r-\widetilde W_r)(t)/2$ eventually exceeds $(d+1/4)t$. Repeated inputs can be omitted. Summing over subsets costs at most the exponential of this bounded sum, by expanding a product of one plus each factor. We may average these bounds with the given weights after the values are fixed. Sum over the disjoint events $T=n$ \emph{before} dividing by $\Pr(G)$. The unconditional bound is $C\sum_n\Pr(T=n)\le C$. The case of time zero has zero loss. Markov's inequality gives the first assertion.

For the last assertion let $w=V_r-t-\widetilde W_r$ with the indicated modification to $V_r$ at finite order. At a selected visit the conditional probability of $Y_i>u$ with current value inside the small chart is at most $C e^{-d w(z_i^-)-u}$ for $u\ge0$, by the proof of Theorem~\ref{landing}. Set the score to zero outside that chart under the unrestricted law. The conditional exponential moment at $1/2$ is at most $1+C e^{-d w(z_i^-)}$. Here $z_i^-$ is known before the evaluation. These error terms have bounded total along \emph{every} history by the same packing estimate using past separation alone. The exponential of half the partial sum minus the sum of the error terms is a nonnegative supermartingale when started at one, taking both increments zero at other times. Thus the exponential moments of the partial sums are bounded. Apply monotone convergence, restrict to $G$ and integrate.
\end{proof}

\begin{corollary}\label{faststop}
For every $0<\beta<1$ the stopped derivative bound holds with $C_\beta e^{-\beta t}$ in place of $Ce^{-t/2}$ and $\beta^{-1}\log p_{abl}$ in the weighted maximum. At finite order one may use
\[
 \widehat W_{r,\beta}(z)=W_r(z)+(d/\beta)z .
\]
In the smooth case keep $W$. The total landing bound holds with exponent $\beta$ and, at finite order, with $V_r(z)+z$.
\end{corollary}
\begin{proof}\pr{faststop}
In the determinant estimate the integral of $|u|^{-\beta}$ on $[-1,1]$ is finite. The same projections and successive conditioning give the individual factors with exponent $\beta$ in place of $1/2$. At a fixed stop the balls about unrepeated inputs with radii $e^{-\widehat z_i}/3$ are disjoint by the two-sided isolation test. Their volumes are bounded below by a common positive constant times $e^{-d\widehat z_i}$. Thus the sum of the factors stays bounded even when the linear contribution to the exponent is exactly $d\widehat z_i$. In the smooth case superlinear growth gives the same bound up to a constant. For landing, integrating the conditional tail against $\beta e^{\beta u}$ costs only the factor $\beta/(1-\beta)$. Separation from the past gives at most $C e^{d(j+1)}$ visits of depth in $[j,j+1)$, while the error per visit at finite order is at most $C_\beta e^{-dj}(2+j)^{-4d}$. This is summable after counting visits. The same supermartingale argument applies.
\end{proof}

In particular, for any fixed sequence of such rules $T_j$, almost surely in the map and initial point,
\[
 \widehat D_1(0,T_j;T_j)\le (1+\epsilon)\log(1+j)+O_{f,x,\epsilon}(1)
 \qquad\text{at all finite stops}
\]
for every $\epsilon>0$, by summability with $\beta$ close enough to one. At finite order choose also $d/\beta\le 2d+1$ to use the original cost. This includes the $j$th switch however long the intervening excursion. One can charge a single late landing of very large excess even if it follows arbitrarily many ordinary visits. The rule choosing the targets must still use only past information.

There is a corresponding open-set conclusion at a fixed number of switches. It clarifies an issue with transferring a bound at a possibly infinite stopping time. Fix an open set of maps and a prescribed finite integer $s$. Take $T$ to be the time of the $s$th switch in the ball, with infinity allowed. Within this open set the law in the theorem gives a map at which the mass of finite stops of loss $>t$ is at most $2Ce^{-t/2}$ in $m_B$. For any $\eta>0$ take a finite $L$ so that stops beyond $L$ but finite have mass below $\eta$ there. At every sufficiently close map $g$ the mass of finite stops of loss $\ge t+1$ is at most
\[
 2Ce^{-t/2}+3\eta+
 \big(m_B\{T(g)<\infty\}-m_B\{T(f)<\infty\}\big)^+ .
\]
Indeed the finite stop tests through $L$ are locally constant in their ball decisions almost everywhere, and their large loss test is closed there. The mass of stops through $L$ is continuous. Apply upper semicontinuity to the bad part through $L$ and subtract the continuous part from the total for the tail. If $T$ is finite almost everywhere at $f$, the last term vanishes. For unrestricted switching it measures the new mass that might first reach the prescribed count after any previously chosen horizon. The estimate for a fixed rule under a probability on maps alone cannot discard this term. It is bounded by $m_B(E_s(g)\setminus E_s(f))$, to which Theorems~\ref{flux} and \ref{relative} apply. If the selected reference map is a simultaneous continuity point, \eqref{gain} controls this correction for all $s$ at once. The selection by expectation gives no such continuity assumption.

\subsection*{Where the derivative estimate vanishes}
For clarity, if every empirical limit of an orbit has nonpositive top exponent almost everywhere, no partition into $o(n)$ pieces can extract linear positive growth from their derivatives. For fixed $q$, the sum of positive log norms over such a partition is bounded by
\[
 \frac1q\sum_{i<n}\log^+\|D_{f^ix}f^q\|+O_f(q\,\#\text{pieces})
\]
by averaging the $q$ possible offsets, with partial end blocks estimated separately. On an empirical subsequence divide by $n$, pass to the limit and then let $q$ increase by the subadditive ergodic theorem and bounded convergence. This proves the assertion by compactness. At positive density of cuts the sum of any unbounded nondecreasing costs of logarithmic isolation depth tending to infinity dominates $n$, if isolation is measured against the past. Indeed at most a fixed packing number of inputs can be separated from all predecessors by a fixed radius. The signed comparison in \eqref{relativeeq} keeps its full exponent in this case, irrespective of either derivative estimate. A uniform upper bound on the unmatched initial mass is still required.

\section{One ball and the full topology}\label{end}
The ordinary frequency converges if and only if the return ratios converge for infinitely many returns, with the finite-return case assigned limit zero. In fact between two consecutive returns $T_j$ and $T_{j+1}$ the frequency is between $j/T_j$ and $j/T_{j+1}$, and the latter differs from the next ratio by $1/T_{j+1}$. Thus divergence is an infinite alternation across some rational gap.

We give the details relating this test to the full problem. At a generic map, almost every point with converging empirical probabilities has a limit giving $\partial B$ mass zero. To see this integrate the limiting measures on the convergence set against $m$ and call the result $\nu_f$. Evaluation on $\partial B$ is Borel by the Cauchy criterion and measurable integration. If it exceeds $c>0$ on a nonmeagre set it does so on a residual subset of an open set. Choose more than $2/c$ diffeomorphisms $h$ near the identity carrying $B$ onto concentric balls with pairwise disjoint boundaries and with inverse Jacobians below two. Use radial flows with cutoffs, so close that all the conjugated open sets have a common open subset. For one $f$ there, all $h^{-1}fh$ meet the bound by Baire's theorem. Conjugacy then gives $\nu_f(h\partial B)>c/2$ for every such $h$, impossible.

Conversely, convergence in $B$ almost everywhere extends to almost every start on $M$ by shifting to the first hit and using nonsingularity. By conjugating a residual set, this conclusion holds simultaneously for a countable family of images of $B$ giving a dense choice of centres and radii in coordinate charts covering $M$. Such images are obtained by shrinking the ball in its chart and moving it by local flows along paths, using transported charts. More explicitly, take one transported ball about each point, pass to a finite subcover and inside each chart move and shrink by coordinate flows. Squeezing between inner and outer balls shows that two empirical limits agree on every sufficiently small ball whose boundary is null for both. For each centre at most countably many radii are excluded. Integrating radial approximate identities in each chart gives equality of the measures. This proves the equivalence used in Theorem~\ref{category}.

Finally, generic nullity holds if and only if, for each rational gap, every nonempty open set has a nonempty open subset on which some $E_s$ has $m_B$-mass at most $1/2$ for all maps. Indeed nullity and continuity of the finite-count masses at generic points give that test. If nullity fails, some fixed gap has positive infinite-switch mass on a nonmeagre set. A diffeomorphism supported in $B$ can carry a concentric closed subball of relative volume $>1-\epsilon/2$ affinely to a sufficiently small ball at a density point of the switching set. Use a contraction and a translation with cutoffs. Its inverse sends the set to one of relative mass $>1-\epsilon$, and conjugacy preserves the visit letters. Countably many centres and factors suffice by continuity in measure of the affine changes on the closed subball. Thus for one such conjugacy the larger bound holds on a nonmeagre set, hence on a residual subset of some open set by Borel measurability. Take $\epsilon<1/2$.

For completeness the largest residual lower bound on $m_B(E_\infty)$ in a given open set $\mathcal O$ for one fixed gap is
\[
 \inf_{\varnothing\ne\mathcal V\subset\mathcal O,\ s\ge1}
       \ \sup_{g\in\mathcal V,\ N<\infty}m_B\{S_N(g)\ge s\},
\]
with $\mathcal V$ open. For every rational number below this value each count exceeds that number on an open dense subset of $\mathcal O$. Intersect these sets, then use continuity of volume from above in the count. Conversely test any residual lower bound inside each $\mathcal V$. By the conjugacy argument the supremum over $\mathcal O$ is zero or one. Neither a positive measure on a single wandering domain nor a probability estimate on maps settles this alternative.

\begin{question}
For each fixed accuracy $e$ and $\eta>0$, must every open set of smooth surface diffeomorphisms contain a nonempty open set with a common finite density bound $C$ in \eqref{bounded}, even on the initial volume with only neutral empirical limits?
\end{question}

\end{document}